\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.3in,textheight=8.9in,
  hcentering,top=1.0in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,microtype,fancyhdr}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage{lmodern}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={Rate-One Adaptive Laconic Function Evaluation for Circuits of Depth up to n/16 from Polynomial-Modulus Plain Decision-LWE},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Rate-one laconic function evaluation, adaptive security, plain decision-LWE, polynomial modulus, NC2 circuits, NC1 circuits, deterministic branching programs},
  pdfkeywords={laconic function evaluation, rate-one communication, adaptive security, plain decision-LWE, polynomial modulus, NC2, NC1, branching programs, checked rounding, standard model}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\NCone}{\mathsf{NC}^1}
\newcommand{\NCtwo}{\mathsf{NC}^2}
\newcommand{\Setup}{\mathsf{Setup}}
\newcommand{\Compress}{\mathsf{Compress}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\Sim}{\mathsf{Sim}}
\newcommand{\Col}{\mathsf{Col}}
\newcommand{\Pad}{\operatorname{Pad}}
\newcommand{\Read}{\operatorname{Read}}
\newcommand{\MSB}{\operatorname{MSB}}
\newcommand{\bit}{\operatorname{bit}}
\newcommand{\adv}{\operatorname{adv}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\NAND}{\operatorname{NAND}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\Zring}{\mathbb{Z}}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\1}{\mathbf{1}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint~#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{-1.8em}
    \parbox{0.94\linewidth}{\centering\Large\bfseries\@title\par}\par
    \vspace{0.7em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{0.35em}
    \@date
  \end{center}}
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.05em \@plus\p@}%
    \setlength\@tempdima{1.75em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\title{Rate-One Adaptive Laconic \texorpdfstring{F\kern.05em unction}{Function} Evaluation for Circuits of Depth up to \texorpdfstring{$\lfloor n/16\rfloor$}{n/16} from Polynomial-Modulus Plain Decision-LWE}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}\kern.48pt.} \and Peiwei Wu}
\date{2027-01-03}

\newcommand{\RefRange}[2]{\ref{#1}\kern.65pt--\kern.65pt\ref{#2}}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
We construct a rate-one adaptive laconic function evaluation scheme for single-output Boolean circuits of fan-in two and depth at most $\lfloor n/16\rfloor$. In the honest-digest experiment, a classical polynomial-time adversary chooses both circuit and input after seeing the common reference string (CRS). For each integer $a\ge1$ fixed before setup, we allow $1\le m\le n^a$ input bits and at most $n^{2a+1}$ gates. This covers every fixed nonuniform $\NCtwo$ or $\NCone$ class and every fixed class of deterministic polynomial-size branching programs. The padded CRS has $n^{50}$ bits and the digest $n^{530}$. The ciphertext length is $|ct|=m+n^{950}$, so $|ct|/m\to1$ as $m/n^{950}\to\infty$.

We follow the encrypted-seed masking and hybrid order of Abram, Malavolta, and Roy, whose encoder-privacy theorem requires superpolynomial $q/B$ for absolute error bound $B$. Here both the modulus $q$ and the modulus-to-noise ratio $q/\sigma$ are strictly polynomial, with $B=n$ and $\sigma=\sqrt{n/2}$ for centered binomial errors. Security rests on plain decision-LWE alone, without Ring-LWE or DCR.

A logarithmic-depth generator expands the seed inside the shared circuit without random oracles or obfuscation. Parallel key refresh along an acyclic chain avoids a circular security assumption. When checked rounding fails, linear sharing over $\Ftwo$ lets the simulator retain the entire transcript. We prove sharp acceptance bounds for scalar checks.
\end{abstract}

\tableofcontents

\section{Shared Gates and the Cost of Encoding}
\label{sec:intro}

Suppose two gates read the same wire and a third combines their outputs. Each repetition of this pattern adds three gates and doubles the number of paths from the original wire. The receiver need only evaluate each gate once. How much must the sender communicate?

In laconic function evaluation (LFE), the receiver compresses a circuit $C$ into a short digest $d=\Compress(p,C)$ under a common reference string (CRS) $p$~\cite{QWW18}. The sender holds $x\in\{0,1\}^m$ and sees only $p$ and $d$. Encoding must take time independent of $|C|$. From the ciphertext the receiver learns $C(x)$, and a simulator given the public data, the circuit, the input length and this one bit must account for the receiver's entire view.

We ask for a ciphertext of $m+\mathrm{poly}(n)$ bits under plain LWE with polynomial modulus, even when the adversary sees the CRS before choosing either the circuit or the input. The coefficient of the input length matters here. A separate field of independent uniform residues, one per input bit, would already cost a factor logarithmic in the modulus.

For honest digests we obtain this bound for single-output circuits of depth up to $\lfloor n/16\rfloor$. The class bounds are fixed before setup, but the wiring may depend on the CRS. The sender transmits one masked copy of $x$. The rest of the ciphertext lets the receiver evaluate $C$ with all its shared gates intact.

At each level of the directed acyclic graph (DAG), the receiver refreshes all live wires in parallel along a chain of independently sampled keys $s^{(0)} \to s^{(1)} \to \cdots \to s^{(n)}$. In the example above, both successors read the same refreshed wire. When their outputs meet, the error estimate needs only the bounds for those two inputs, even if their errors are correlated. This permits depth up to $\lfloor n/16 \rfloor$ with the same error bound $n^{405}$ after every refresh.

Following Construction~8 of Abram, Malavolta, and Roy~\cite{AMR26}, the sender transmits $c = x \oplus \Pad_m(\omega)$ together with an encryption of a seed $\omega$ of length independent of $m$. To compute $\Pad_m(\omega)$, we use a public affine map over $\Ftwo$ to reduce the private randomness needed to sample centered binomial errors. The resulting length-doubling generator has logarithmic depth. Its binary expansion tree supplies $\Pad_m(\omega)$ inside the encrypted DAG. We also follow their order of replacement. Once we simulate the randomized decryption instructions, we can remove every encrypted key and seed bit. Only then do we replace the pad by uniform bits, so ordinary pseudorandomness under the same plain decision-LWE assumption suffices.

To read one bit under the last key, the receiver runs a randomized permutation program. For each query to the encrypted output, the receiver's computation selects one of two instructions. Transferring this choice involves checked rounding. Even a single check on a uniform residue can erase a share with inverse-polynomial probability. Discarding such transcripts could therefore cost more than a negligible simulation error. We keep them in full and use linear sharing over $\Ftwo$ to hide the unselected bit on the exposed rows.

Section~\ref{sec:obstruction} gives sharp acceptance counts for the scalar checks. Its two limitations concern proofs that charge every erasure in full and formats that encode independent shifts in a separate field. Other simulations and encodings remain possible. All ingredients of the reduction are proved under Assumption~DL.

The matrices in this assumption are uniform over the residue ring. No number field enters the construction. For background on the structured setting, see work on principal ideals in number fields~\cite{BS16}, short generators in cyclotomic rings~\cite{CDPR16}, Stickelberger class relations~\cite{CDW17}, and ideal lattices with preprocessing~\cite{PHS19}.

\subsection{The adaptive experiment and the main theorem}
\label{sec:conventions}

We write $\log = \log_2$, $[v] = \{1, \ldots, v\}$, and $h = \lceil \log n \rceil$. Algorithms use fair coins and run in worst-case polynomial time. A function is negligible if for each positive integer $b$ its absolute value is eventually at most $n^{-b}$. Two ensembles are computationally indistinguishable if every classical polynomial-time test has negligible difference in acceptance probabilities. Polynomial bounds may depend on the fixed public class parameter $a$.

In computational statements, \emph{given} always refers to a joint experiment. A classical polynomial-time algorithm uses the honest setup to sample the retained state, auxiliary inputs and offsets jointly before the relevant fresh coins are drawn. We sometimes fix these data to count outcomes. The computational assumption still applies to the joint distribution.

The choice of an integer $a \ge 1$ \emph{before} setup determines the following parameters.
\[
  r = 4a + 1024,\quad
  \ell = 64rh,\quad
  q = 2^\ell,\quad
  R = \Zring/q\Zring,\quad
  M = n\ell,\quad
  w = (n + 1)\ell,\quad
  t = nM.
\]
Let $\chi$ be the centered binomial distribution given by the sum of $n$ independent fair bits minus the sum of $n$ more independent fair bits. Every draw from $\chi$ has absolute value at most $n$. Each bit has mean $1/2$ and variance $1/4$, and distinct centered bits have zero covariance by independence, so $\chi$ has mean $0$, variance $n/2$, and standard deviation $\sigma = \sqrt{n/2}$. For all $n \ge 2$, using $\log n \le h \le 2\log n$ and $1 \le \sigma \le \sqrt{n}$,
\[
  n^{64r} \le q \le n^{128r},
  \qquad
  n^{64r - 1/2} \le \frac{q}{\sigma} \le n^{128r}.
\]
Thus $r = 4a + 1024$ is constant once $a$ is fixed. Both $q$ and the modulus-to-standard-deviation ratio $q/\sigma$ are strictly polynomial in $n$, with the quantifiers in the order
\[
  \forall a \in \mathbb{N}\ \exists\ \text{a strictly polynomial-modulus parameterization supporting class } a.
\]
In Theorem~\ref{thm:main} the modulus exponent may vary with the class. A single setup need not accommodate all circuit-size exponents $a$ simultaneously.

\paragraph{Assumption DL (Plain Decision-LWE).}
For $N = n^7$, let $D \in R^{N \times n}$, $s \in R^n$, and $u \in R^N$ be mutually independent uniform random variables, and let $e \leftarrow \chi^N$ be independent. Assume
\[
  (D, Ds + e) \ \simeq_c\ (D, u).
\]
A reduction that needs fewer than $N$ rows uses a prefix. We write $\adv_{\mathrm{DL}}$ for the absolute distinguishing gap of a test in this experiment. The assumption involves one matrix, one secret and independent additive errors. We reduce the cases of a binary public matrix and of several secrets to this experiment. We make no additional assumption about correlated errors, hinting PRGs or encryptions of related keys.

\paragraph{Admissible circuits.}
The function compressed by the receiver is a \emph{single-bit-output} Boolean circuit $C : \{0, 1\}^m \to \{0, 1\}$ of arity $1 \le m \le n^a$, with at most $n^{2a+1}$ gates in its output cone and depth at most $\lfloor n/16 \rfloor$. Each gate may compute any truth table on at most two inputs, with unrestricted fan-out. Inputs and constants have depth $0$. We may discard gates outside the output cone. The description length $|C|$ supplied by an efficient chooser is polynomial in $n$, and the input arity $m$ is public. A constant function of zero inputs may be given a dummy input fixed to $0$.

Nonuniformity concerns the circuits we can evaluate. The selected $C$ may belong to any nonuniform polynomial-size family within the stated bounds (Section~\ref{sec:scope}). Security quantifies over classical polynomial-time two-stage tests in the honest-digest CRS model.

\paragraph{Adaptive security for honest digests.}
After setup draws $p \leftarrow \Setup(1^n)$, an arbitrary classical polynomial-time first stage receives $p$ and returns $(C, x, z)$ of the prescribed type, where $x \in \{0, 1\}^m$ and $z$ is arbitrary retained state. The experiment computes $d = \Compress(p, C)$ deterministically. Thus the first stage can compute $d$ itself before it settles on $x$. A classical polynomial-time second stage receives $(p, C, x, z, d, ct)$.
\begin{itemize}
\item \emph{Correctness.} We require $\Dec(p, C, \Enc(p, d, x)) = C(x)$ except with negligible probability.
\item \emph{Adaptive encoder simulation.} There is a single polynomial-time simulator $\Sim$ such that for every such two-stage adversary, the views produced by $ct \leftarrow \Enc(p, d, x)$ and $ct \leftarrow \Sim(p, C, m, C(x))$ are computationally indistinguishable.
\end{itemize}
The receiver has no private state and sends only the honest deterministic digest. The guarantee excludes fabricated digests, interactive channels and coherent quantum decryption oracles. The communication bounds below are for a single output bit.

\begin{theorem}[Rate-one adaptive LFE from polynomial-modulus plain decision-LWE]
\label{thm:main}
For every fixed integer $a \ge 1$, under Assumption~DL (strictly polynomial modulus $q = 2^{64(4a+1024)\lceil \log_2 n\rceil}$ and strictly polynomial modulus-to-noise ratio $q/\sigma$), the experiment above admits an honest-digest adaptive LFE scheme $(\Setup, \Compress, \Enc, \Dec)$ for single-bit-output circuits of arity $1 \le m \le n^a$, size at most $n^{2a+1}$, and depth at most $\lfloor n/16 \rfloor$, with padded bit-lengths (for all sufficiently large $n$)
\[
  |p| = n^{50},\qquad |d| = n^{530},\qquad |ct| = m + n^{950}.
\]
The three displayed communication exponents are independent of the class parameter $a$, whereas the modulus exponent depends on the fixed class parameter $a$. No parameter is chosen from the size, depth, or wiring of the particular circuit after setup. The encoder runs in time $(m + 1)\operatorname{poly}(n)$ (with an exponent independent of $a$) without reading $C$, while compression, decoding, and simulation run in time polynomial in $n$ and $|C|$ for fixed $a$. The construction uses no random oracle, obfuscation, circular encryption, Ring-LWE, DCR, or auxiliary hardness hypothesis.
\end{theorem}

The overhead $n^{950}$ is independent of $a$, even for $a > 950$. The coefficient of $m$ in $|ct|$ is exactly $1$ for every $m$, so
\[
  \frac{|ct|}{m} = 1 + \frac{n^{950}}{m} \longrightarrow 1
  \qquad\text{whenever } \frac{m}{n^{950}} \longrightarrow \infty.
\]
For example, $a = 1000$ permits $m = n^{1000}$, giving $|ct|/m = 1 + n^{-50} \to 1$. At $m = n^{950}$ the ratio is still $2$, and for $m = o(n^{950})$ the overhead dominates. Section~\ref{sec:scope} treats nonuniform $\NCtwo$, $\NCone$, and deterministic polynomial-size branching programs. The large exponents make the construction impractical.

\paragraph{How the receiver reads the output.}
The receiver's public computation ends with a short ciphertext column $\Col_C(Y) \in R^{n+1}$, where $Y$ is the public evaluation string in the ciphertext. Reading the column takes the terminal key $s^{(n)}$. The encoder knows the key, while the receiver has the circuit needed to compute the column. The fixed permutation program separates the two kinds of information. The encoder sends Kilian-randomized instructions for key bits directly. For a column bit, the encoder has only a digest of the computation of that bit and uses a coded weak oblivious transfer to deliver the selected instruction.

This division also determines the order of the security proof. Once we simulate the transfers, only the selected instructions matter. Their product is determined by the output bit, so we can resample the list subject to this product. Only then can we replace $Y$ by a uniform string. Table~\ref{tab:roadmap} gives the dependencies.

\begin{table}[htbp]
\centering
\small
\begin{tabularx}{\linewidth}{@{}L{3.5cm}L{5.6cm}Y@{}}
\toprule
Result & What it establishes & Role in proof \\
\midrule
Lemmas~\RefRange{lem:affine}{lem:pad} & Public-affine binomial PRG expands a hidden seed after setup & Final hybrid of Lemma~\ref{lem:remove-Y} \\
Lemmas~\RefRange{lem:arith}{lem:compiler} & Public column $\Col_C(Y)$ is computable at fixed padded depth with shared DAG gates & Digest generation and correctness \\
Lemma~\ref{lem:remove-Y} & Entire public string $Y$ is indistinguishable from uniform once other coin uses are gone & Final hybrid of Section~\ref{sec:scheme} \\
Lemmas~\RefRange{lem:bin-sample}{lem:exposed-sim} and Theorem~\ref{thm:transfer} & Joint adaptive simulation of all instruction transfers from selected bits alone & First hybrid of Section~\ref{sec:scheme} \\
Lemma~\ref{lem:kilian} & Masked instruction list depends only on its forced product $\alpha^{C(x)}$ & Removal of direct key dependence \\
Theorem~\ref{thm:extremal} and Corollaries~\RefRange{cor:joint}{cor:barriers} & Exact extremal scalar rounding counts and restricted barriers & Optimality of checked rounding in Section~\ref{sec:obstruction} \\
\bottomrule
\end{tabularx}
\caption{Roadmap of the main construction, security proof, and scalar rounding analysis.}
\label{tab:roadmap}
\end{table}

The explicit estimates throughout the proof use the following working range.
\begin{equation}
  n \ge 2^{20},\qquad \ell \le n,\qquad 16(48a h^2 + 1) \le n.
  \label{eq:working-range}
\end{equation}
These inequalities imply $r \le n$, $M \le n^2$, $w \le n^3$, and $t \le n^3$. For every fixed $a \ge 1$, condition~\eqref{eq:working-range} holds eventually. Indeed, if $2^{j-1} < n \le 2^j$, then $h^2/n \le j^2 / 2^{j-1}$, which shrinks by at least $(6/5)^2/2 < 3/4$ at each increment $j \ge 5$, and $(4/3)^k \ge 1 + k/3$ by expanding the product. On the finite exceptional set of $n$ violating~\eqref{eq:working-range}, all algorithms replace $n$ by the least integer $n' \ge \max(n, 2^{20})$ satisfying~\eqref{eq:working-range}. Searching for $n'$ takes constant time depending only on $a$ on this finite set. The circuit arity, size, and depth restrictions at the original $n$ remain valid at $n'$ by monotonicity, and asymptotic security, polynomial running times, and communication bounds are unchanged. Throughout the remainder of the paper, $n$ denotes the working integer.

\subsection{Comparison with prior work}
\label{sec:prior}

The communication bound depends on what the receiver may compute and when the adversary must commit to the challenge. Table~\ref{tab:comparison} uses $m$ for the input length, $u$ for the output length and $D$ for the prescribed depth. In Theorem~\ref{thm:main}, both $C$ and $x$ may depend on the CRS.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}L{1.86cm}L{2.87cm}L{3.25cm}L{2.36cm}Y@{}}
\toprule
Work & Computation and output & Assumption & Security & Communication or scope \\
\midrule
QWW~\cite{QWW18} & Depth $D$, $u$ bits & LWE, subexponential ratio & $x$ early & Depth-dependent overhead. \\
NRS~\cite{NRS21} & Branching programs, $u$ bits & LWE, polynomial factors & $C,x$ early & Modulus bit length additive in depth. \\
Ro\c{s}ie~\cite{Ros22} & $\NCone$, $u$ bits & Ring-LWE, polynomial factors & Adaptive & Based on bounded-collusion FE. \\
HLL~\cite{HLL23} & Unbounded depth, bounded output length & Circular small-secret LWE & $C,x$ early & Two-phase encoding. \\
Wee~\cite{Wee24} & Depth $D$, one bit & Succinct LWE & $x$ early & Overhead trades off against CRS size. \\
Wee~\cite{Wee25} & Depth $D$, one bit & Succinct LWE & $x$ early & Additive overhead polynomial in $D,\lambda$. \\
AMR~\cite{AMR26} & Depth $D$, $u$ bits & LWE, superpolynomial $q/B$ & Adaptive & $m+u$ plus depth-dependent overhead. \\
AMR~\cite{AMR25b} & RAM, $u$ bits & Ring-LWE & Adaptive & Overhead linear in time at fixed memory and security. \\
MORS~\cite{MORS25} & Bounded arithmetic circuits, predicate output & DCR for AB-LFE & Adaptive AB-LFE & Ordinary LFE also uses LWE. \\
\midrule
This work & Depth $\le\lfloor n/16\rfloor$, one bit & Plain decision-LWE, polynomial $q$ & Adaptive, honest digest & $m+n^{950}$ bits. \\
\bottomrule
\end{tabularx}
\caption{LFE results and the related attribute-based primitive (AB-LFE). An early choice is fixed before the CRS. The RAM row gives the adaptive parameters.}
\label{tab:comparison}
\end{table}

\paragraph{Rate and noise.}
The closest comparison is Construction~8 of Abram, Malavolta, and Roy~\cite{AMR26} (pp.~\mbox{48--49}). Their sender XORs the input with the expansion of a short seed and encrypts the seed under GSW for homomorphic evaluation. We follow Theorem~6.3 in replacing the seed ciphertext before replacing the masked input (hybrids $H_6$ and $H_7$).

Their Theorem~6.4 gives adaptive LFE at depth $D$ with $u$ output bits using
\[
    m+u+D\cdot\mathrm{poly}(\lambda,\log m,\log u,\log D)\quad\text{bits}.
\]
The distinction already arises in the encoder-privacy proof. Their Theorem~6.3 requires superpolynomial $q/B=2^{\omega(\log\lambda)}$ even for $u=1$. In their Section~2.1 the absolute error satisfies $|e|\le B$ almost surely. For nonconstant errors, $0<\sigma\le B$ implies $q/\sigma\ge q/B$, so changing the noise convention cannot remove the superpolynomial requirement. Their Section~6.2 also uses a superpolynomial intermediate sharing modulus. Here $B=n$ and both ratios are polynomial for each fixed class.

\paragraph{Timing of the challenge.}
In the selective LFE of Quach, Wee, and Wichs~\cite{QWW18}, only the input must precede the CRS. They use a subexponential LWE ratio and address adaptivity separately under adaptive LWE in Section~4.5. Naccache, Ro\c{s}ie, and Spignoli~\cite{NRS21} use branching programs to make the modulus bit length additive in the depth. Their Figure~1 distinguishes two experiments. Although Appendix~A, Theorem~3 mentions adaptive security in the text, the displayed advantage is for \texttt{sFULL-SIM-LFE}, and the first reduction receives both message and circuit before generating the CRS. We therefore compare the selective guarantee. Ro\c{s}ie~\cite{Ros22} obtains adaptive $\NCone$ evaluation using Ring-LWE with polynomial approximation factors and builds on the functional encryption of Agrawal and Rosen~\cite{AR17}.

Other constructions relax the depth bound or change the dependence on setup. Hsieh, Lin, and Luo~\cite{HLL23} give unbounded-depth LFE under circular small-secret LWE with function-selective correctness and very selective security (ePrint, Corollary~17). Their ABE framework~\cite{HLL24} uses evasive inner-product functional encryption. Wee~\cite{Wee24,Wee25} gives selective LFE from succinct LWE with ratio $2^{n^\epsilon}$ for fixed $0<\epsilon<1$ (Corollary~3 in both ePrint papers). The first trades CRS size against ciphertext overhead. The second bounds both by $\mathrm{poly}(D,\lambda)$ and also gives key-policy and ciphertext-policy ABE.

For RAM running time $T$ and memory $L$, Abram, Malavolta, and Roy~\cite{AMR25b} give two guarantees (ePrint, informal Theorems~1.2 and~1.3). Under Ring-LWE the adaptive encoding costs $m+u+T\cdot\mathrm{poly}(\log L,\lambda)$ bits. With an additional circular decomposed-LWE assumption, their selective result reduces the additive term to $\mathrm{poly}(\log T,\log L,\lambda)$. Meyer, Orlandi, Roy, and Scholl~\cite{MORS25} obtain function-private AB-LFE under decisional composite residuosity (DCR) in Corollary~20 of their ePrint paper. Their application to ordinary LFE adds homomorphic encryption from standard LWE. The adaptive experiment in Definition~45 concerns the attribute-based primitive.

Kim~\cite{Kim26} gives selective secret-key ciphertext-policy ABE for polynomial-size circuits without a setup depth bound, assuming quasipolynomial hardness of LWE with superpolynomial modulus-to-noise ratios. Zhang, Yu, Yang, and Susilo~\cite{ZYYS26} give laconic oblivious transfer with context security against malicious receivers and universal composability against malicious senders. Cheng and Datta~\cite{CD26} give adaptive epoch-based batched identity-based encryption from LWE.

\paragraph{Tools for evaluation and encoding.}
We use matrix operations from Gentry, Sahai, and Waters~\cite{GSW13} and the public circuit-evaluation approach of Boneh et al.~\cite{BGG14}. The readout combines Barrington's width-five programs~\cite{Bar89}, encrypted permutation evaluation following Brakerski and Vaikuntanathan~\cite{BV14}, and Kilian's product randomization~\cite{Kil88}. D\"ottling et al.~\cite{DGGM19} use trapdoor hashing for sublinear communication in oblivious transfer. Brakerski et al.~\cite{BDGM19} give rate-one FHE and homomorphic time-lock puzzles via linear decryption. The hinting generators of Koppula and Waters~\cite{KW19} serve chosen-ciphertext transformations for ABE and one-sided predicate encryption. Here the pad is switched only after the seed encryptions disappear, so ordinary pseudorandomness suffices.

\subsection{Probability and representation conventions}
\label{sec:prelims}

For distributions $P, Q$ on a finite set, write $\TV(P, Q) = \frac{1}{2}\sum_x |P(x) - Q(x)|$. Because both distributions sum to $1$, the sum of positive differences equals the magnitude of the sum of negative differences, so any $[0, 1]$-valued test has expectations differing by at most $\TV(P, Q)$ (with equality for the indicator of $\{P > Q\}$). Consequently, total variation contracts under arbitrary randomized postprocessing, and when two joint distributions share a common first marginal, their total variation equals the expectation of the conditional total variation. Any coupling agreeing except with probability at most $\epsilon$ bounds $\TV$ by $\epsilon$. For a union of events, the sum of their indicators dominates the indicator of the union.

For a polynomial sequence of $J > 0$ consecutive computational replacements with acceptance probabilities $p_0, \ldots, p_J$, suppose a single DL challenge realizes each adjacent step in the same orientation. To sample the transition in bounded time, the reduction draws a uniform slot among $J' = 2^{\lceil \log J \rceil}$ slots, generating identical distributions on both sides of unused slots. The signed difference equals
\[
  \frac{1}{J'}\sum_{j=1}^J (p_{j-1} - p_j) = \frac{p_0 - p_J}{J'},
\]
which bounds $|p_0 - p_J|$ by $2J$ times the advantage of that single reduction. The reduction may select its slot before generating the public parameters. If the adaptive context leaves that slot inactive, both experiments run the same branch. Any statistical discrepancies in realizing adjacent hybrids add via the triangle inequality. Composing efficient postprocessing with the final test yields a valid DL test.

Multiplying a negligible function by any fixed polynomial remains negligible. In particular, any fixed polynomial times $2^{-n/2}$ is negligible. For $j \ge 2b$, counting $b$-subsets gives $2^j \ge \binom{j}{b} \ge (j/2)^b / b!$, applied with $j = \lfloor n/2 \rfloor$ and $b$ exceeding the polynomial degree plus any target inverse-power exponent.

We use $[z]_q \in \{0, \ldots, q-1\}$ for the canonical integer representative of $z \in R$, serialized in low-to-high bit order. Uniform elements of $R$ use exactly $\ell$ bits. Put $g = (2^k)_{0 \le k < \ell}$, $G_j = I_j \otimes g$ (the $j$-row block-diagonal matrix with $j$ copies of $g$), and $G = G_n$. For a $j$-row matrix $U$ over $R$, let $\cD(U)$ replace each row by the $\ell$ binary rows of canonical digits of its entries. Then
\[
  G_j \cD(U) = U,\qquad \bit(s) = \cD(s),\qquad \psi(s) = s^T G
\]
for any column vector $s \in R^n$. Error bounds always exhibit integer representatives before reduction modulo $q$. Multiplying a row with entries bounded in magnitude by $b$ on the right by any binary matrix of $v$ rows produces entries bounded by $vb$.

\section{A Short Private Seed with a Public Expansion Algorithm}
\label{sec:prg}

To send $c = x \oplus \Pad_m(\omega)$, the sender encrypts just the $2M$ bits of $\omega$, regardless of $m$. This seed has to supply both an LWE secret and the randomness for the errors. Sampling the errors bit by bit would consume more private bits than the generator produces. We therefore move most of this randomness into the public parameters.

The resulting guarantee concerns $\Pad_m(\omega)$ once the only remaining use of $\omega$ is its expansion. Section~\ref{sec:scheme} explains how the simulation reaches this point.

Independently of the transfer matrices of Section~\ref{sec:wide-transfer}, setup draws three mutually independent uniform arrays
\[
  D_0 \in R^{4n \times n},\qquad U \in \Ftwo^{8n^2 \times M},\qquad v \in \Ftwo^{8n^2}.
\]
We denote this public tuple by $p_g$. We partition $8n^2$ bits into $4n$ consecutive blocks of $2n$ bits, and let $f : \{0, 1\}^{8n^2} \to \{-n, \ldots, n\}^{4n}$ map each block to the sum of its first $n$ bits minus the sum of its last $n$ bits. The generator parses a $2M$-bit seed $\omega$ into its two halves $\bit(s)$ (with $s \in R^n$) and $b \in \Ftwo^M$, and returns
\begin{equation}
  \Gamma_{p_g}(\omega) = \bit\bigl(D_0 s + f(Ub + v) \bmod q\bigr) \in \{0, 1\}^{4M}.
  \label{eq:prg}
\end{equation}
Here $\bit(\cdot)$ decomposes a $4n$-entry column into $4M$ bits. The affine map $Ub + v$ uses $\Ftwo$ arithmetic, and the outer sum uses $R$.

For fixed public coins the affine image need not be close to uniform. The block sums, however, take far fewer values than the underlying bit string. This allows a second-moment estimate for the joint law of the error vector and the public coins.

\begin{lemma}[Sampling error with public coins]
\label{lem:affine}
For independent uniform $U, v, b$, the joint distribution of $(U, v, f(Ub + v))$ has total variation distance at most
\[
  \delta = \frac{1}{2}\sqrt{(2n + 1)^{4n} 2^{-M}} \le 2^{-n}
\]
from $(U, v, e)$ with independent $e \leftarrow \chi^{4n}$. Consequently, any efficient test on $(p_g, \Gamma_{p_g}(\omega))$ versus $(p_g, u')$ (for fresh uniform $\omega \in \{0,1\}^{2M}$ and $u' \in \{0,1\}^{4M}$) has distinguishing gap at most $\delta + \adv_{\mathrm{DL}}(D_g)$ for an efficient DL test $D_g$.
\end{lemma}

\begin{proof}
For any fixed $b \in \Ftwo^M$, the offset $v$ makes $Ub + v$ uniform. For distinct $b, b' \in \Ftwo^M$, the difference $U(b + b')$ is uniform because flipping a single entry of $U$ in a nonzero coordinate of $b + b'$ flips that row's bit independently across rows; since $Ub + v$ is uniform even conditional on $U$, the pair $(Ub + v, Ub' + v)$ is independent uniform.

For each $z \in \{-n, \ldots, n\}^{4n}$, let $\pi_z = \Pr[f(\text{uniform bits}) = z]$ and let $P_z$ be the fraction of $b \in \Ftwo^M$ satisfying $f(Ub + v) = z$ for fixed $(U, v)$. As random variables over $(U, v)$, the $2^M$ indicators $\1_{f(Ub + v) = z}$ are pairwise independent with mean $\pi_z$. Expanding the centered square eliminates cross terms and gives
\[
  \mathbb{E}\bigl[(P_z - \pi_z)^2\bigr] = 2^{-M}\pi_z(1 - \pi_z).
\]
The support size is $S = (2n + 1)^{4n}$. By Cauchy--Schwarz ($\bigl(\sum |d_z|\bigr)^2 \le S\sum d_z^2$) and Jensen's inequality ($\bigl(\mathbb{E}[X]\bigr)^2 \le \mathbb{E}[X^2]$),
\[
  \left(\mathbb{E}\sum_z |P_z - \pi_z|\right)^2
  \le S \cdot 2^{-M}\sum_z \pi_z(1 - \pi_z)
  \le S \cdot 2^{-M}.
\]
Dividing by $2$ yields the joint total variation bound including $(U, v)$. Since $2n + 1 \le 2^{h+2}$, we have $\log S \le 4n(h + 2) \le 12nh$, while $M = 64rnh$ with $r \ge 1024$, so $\delta \le 2^{-n}$.

The first half $s$ of the uniform seed $\omega$ is independent of $(U, v, b)$. After replacing $f(Ub + v)$ by independent $e \leftarrow \chi^{4n}$ at joint TV cost at most $\delta$, forming $\bit(D_0 s + e)$ matches the first $4n \le n^7$ rows of Assumption~DL with independent $(U, v)$, while uniform $R^{4n}$ elements serialize to $4M$ uniform bits. Passing $(p_g, \text{digits})$ to the original test gives $D_g$.
\end{proof}

For $d_m = \lceil \log m \rceil$, the pad tree is a full binary tree of depth $d_m$ with root $\omega \in \{0, 1\}^{2M}$. At each internal node we apply~\eqref{eq:prg} to its label. The first and second halves of the result give the left and right children their $2M$-bit labels. The pad $\Pad_m(\omega) \in \{0, 1\}^m$ takes the first bit of each of the first $m$ leaves from left to right. For $m = 1$ it consists of the first bit of $\omega$, with no expansion.

\begin{lemma}[Adaptive pad expansion]
\label{lem:pad}
Suppose an efficient context sees $p_g$ and any independently sampled public setup, then adaptively chooses $m \le n^a$ and arbitrary auxiliary data. Given either $\Pad_m(\omega)$ for a fresh hidden uniform root $\omega$ or $m$ fresh uniform bits---with no other use of any tree label outside this computation---the distinguishing gap is at most
\[
  B_g\bigl(\delta + \adv_{\mathrm{DL}}(D_{\mathrm{tree}})\bigr),\qquad B_g = 2^{ah + 1} \le 2n^{2a},
\]
for a single efficient DL reduction $D_{\mathrm{tree}}$.
\end{lemma}

\begin{proof}
The order of replacement ensures that the input to each challenged expansion is still hidden and uniform. We visit internal nodes in breadth-first order and replace the children of each visited node by two fresh independent uniform $2M$-bit labels. Conditional on the public parameters and the context, all labels on the current frontier are independent and uniform. This holds for the root, and each replacement preserves it. Descendants below the frontier are evaluated normally as needed.

At an active step the input label has no other use. The reduction can omit that label, insert the challenge digits as its two children and generate the rest of the tree from the independent frontier. This remains true when the computation expands the sibling elsewhere. At the end all leaf bits are independent and uniform.

There are $2^{d_m} - 1 < 2m \le 2^{ah+1} = B_g$ internal nodes. Before generating parameters, $D_{\mathrm{tree}}$ selects a slot $j \in [B_g]$ uniformly and embeds the first $4n$ rows of its DL challenge as $D_0$, sampling $(U, v)$ and all other public arrays honestly. It then runs the context to obtain $m$. If $j > 2^{d_m} - 1$ it outputs the fully uniform pad on both sides. Let $p_j$ be the acceptance probability after replacing the first $\min(j, 2^{d_m} - 1)$ nodes, and let $r_j, u_j$ be the acceptance probabilities of $D_{\mathrm{tree}}$ on real and uniform DL inputs given slot $j$. The activity check is part of the postprocessing in Lemma~\ref{lem:affine}. The lemma therefore applies to the joint law with $p_g$ and gives $|p_{j-1} - r_j| \le \delta$ and $p_j = u_j$. Hence
\[
  |p_0 - p_{B_g}|
  \le B_g \delta + \left|\sum_{j=1}^{B_g}(r_j - u_j)\right|
  = B_g\bigl(\delta + \adv_{\mathrm{DL}}(D_{\mathrm{tree}})\bigr).
\]
Finally, $B_g = 2 \cdot (2^h)^a \le 2n^{2a}$ since $2^h \le n^2$.
\end{proof}

\section{Boolean Arithmetic and a Fixed Decryption Program}
\label{sec:arith}

The expander~\eqref{eq:prg} and the final readout both have to be shallow, for different reasons. Each level of the pad tree adds one expander to the depth. For the readout, depth determines the length of the Barrington permutation program. We compile only this fixed one-bit operation into a program, even when the supplied circuit has depth $\lfloor n/16 \rfloor$. For $s \in R^n$ and $c' \in R^{n+1}$, the operation is
\begin{equation}
  \Read(s, c') = \MSB\!\left(\left[c'_{n+1} + \sum_{j=1}^n s_j c'_j + q/4\right]_q\right),
  \label{eq:read}
\end{equation}
where $\MSB$ extracts the bit of weight $q/2 = 2^{\ell - 1}$.

\begin{lemma}[Circuit depth and size of expander and readout]
\label{lem:arith}
With the public coefficients $p_g$ fixed, a Boolean circuit of fan-in-two AND, OR, XOR, unary NOT, inputs, and constants computes all $4M$ bits of~\eqref{eq:prg} in depth at most $48h$ and with at most $n^{10}$ gates. The same depth and gate bounds hold for~\eqref{eq:read} on variable $(s, c')$.
\end{lemma}

\begin{proof}
Both circuits reduce to sums of at most $n^3$ words of $\ell$ bits modulo $2^\ell$. A carry-save stage groups the words into disjoint triples and replaces each triple $(x', y', z')$ by its bitwise parity $x' \oplus y' \oplus z'$ and its shifted bitwise majority $\bigl(((x' \land y') \lor (x' \land z') \lor (y' \land z')) \ll 1\bigr) \bmod 2^\ell$, keeping unpaired words. At every bit position the count of ones equals parity plus twice majority, so the modular sum is preserved. Each triple costs $7$ gates and depth at most $3$ per bit position. For $v = 3j + b \ge 3$ ($0 \le b \le 2$), we have $v \le 5j$ and hence $v - j \le \frac{4}{5} v$. Because $(4/5)^4 < 1/2$ and $2^h \ge n$, at most $12h$ carry-save stages reduce the count to at most $2$ words (otherwise $n^3 (4/5)^{12h} < n^3 2^{-3h} \le 1$). Since each triple operation drops the word count by $1$, at most $n^3$ triple operations occur in total.

With zero padding the remaining summands are two $\ell$-bit words $x', y'$. Let $u_i = x'_i \land y'_i$ and $v_i = x'_i \oplus y'_i$ ($0 \le i < \ell$). Starting from $c_0 = 0$, the carry recurrence $c_{i+1} = u_i \lor (v_i \land c_i)$ expands to
\[
  c_k = \bigvee_{0 \le i < k}\left(u_i \land \bigwedge_{i < j < k} v_j\right),
\]
and the $k$-th sum bit is $v_k \oplus c_k$ (empty conjunctions are $1$, empty disjunctions are $0$). Balanced pairing reduces $b$ operands to $\lceil b / 2^j \rceil$ after $j$ rounds, so the final carry-lookahead addition uses depth at most $2h + 3$ and at most $4\ell^3 + 4\ell$ gates across all $\ell$ bits.

The sum in~\eqref{eq:read} consists of $n\ell$ shifted words (word $(j, k)$ equals $c'_j$ left-shifted by $k$, truncated to $\ell$ bits, and masked by bit $k$ of $s_j$), together with $c'_{n+1}$ and $q/4$. Each of the $4n$ rows of~\eqref{eq:prg} instead uses the shifted public coefficients of $D_0$ in place of $c'_j$, plus $2n$ words each equal to a coin bit of $Ub + v$ masking $+1$ or $-1$ according to its sign in $f$. Each coin bit is a parity of at most $M + 1 \le n^3$ bits or constants, taking depth at most $3h$ and at most $M + 1$ gates. In both cases every sum involves at most $M + 2n \le n^3$ words, giving total depth at most $3h + 1 + 36h + 2h + 3 \le 48h$. The $8n^2$ coin bits cost at most $8n^2(M + 1)$ gates, and masking plus addition across at most $4n$ sums costs at most $4n(8n^3\ell + 4\ell^3 + 4\ell)$ gates. By~\eqref{eq:working-range} ($\ell \le n$, $n \ge 2^{20}$), the total is strictly below $n^{10}$.
\end{proof}

The readout will serve twice. During evaluation the receiver runs it on an encrypted key to refresh a wire. For the final output, the sender supplies randomized instructions for the same readout. Both uses require the positions of the key queries and column queries to be fixed in advance.

A permutation branching program is a list of instructions. Each is constant or selects one of two permutations in $S_5$ according to a single bit. The output is their product in list order, with the right factor acting first. We denote the identity by $1$ and the $5$-cycle $(1\,2\,3\,4\,5)$ by $\alpha$.

\begin{lemma}[Fixed decryption program~\cite{Bar89}]
\label{lem:program}
There is a fixed, efficiently constructible permutation program $\Pi$ of length $1 \le N_\Pi \le n^{400}$ whose product is $\alpha^{\Read(s, c')}$. Every instruction is constant, queries one bit of $s$, or queries one bit of $c'$, with types fixed before setup.
\end{lemma}

\begin{proof}
The length bound depends on the number of AND gates along a path. Rewriting OR by De Morgan's law and XOR as $(x \lor y) \land \neg(x \land y)$ converts a depth-$d$ circuit over the basis of Lemma~\ref{lem:arith} into an AND/NOT circuit with at most $2d$ AND gates on every path. After unfolding and merging consecutive NOTs by parity, the resulting binary tree has at most $2^{2d+1} - 1$ AND and leaf nodes.

For any target $5$-cycle $\beta \in S_5$, a leaf takes $1$ instruction. Complementing a program of output $P \in \{1, \beta\}$ to $\beta P^{-1}$ preserves length by reversing the list, inverting both choices in every instruction, and left-multiplying both choices of the new first instruction by $\beta$.

The AND step uses a commutator. Let $A_0 = (1\,2\,3\,4\,5)$ and $B_0 = (1\,3\,5\,4\,2)$. Applying $B_0^{-1}, A_0^{-1}, B_0, A_0$ in right-to-left composition maps $(1,2,3,4,5) \mapsto (4,1,5,3,2)$, which is the $5$-cycle $(1\,4\,3\,5\,2)$. Relabeling its entries in cycle order by those of $\beta$ (starting at the least element of $\beta$) conjugates $A_0, B_0$ to $5$-cycles with commutator $\beta$. Concatenating $U', V', (U')^{-1}, (V')^{-1}$ for subprograms $U', V'$ targeting those conjugated cycles yields $1$ if either input is $0$ and $\beta$ if both are $1$, multiplying length by at most $4$. Thus length is at most $4^{2d}$, computable in time polynomial in the circuit size and $4^{2d}$. Applying this to Lemma~\ref{lem:arith} with $d \le 48h$ gives $N_\Pi \le 4^{96h} = 2^{192h} \le n^{384} \le n^{400}$.
\end{proof}

\section{Evaluation of the Shared Circuit on the Masked Input}
\label{sec:eval}

A single wire may feed many gates whose outputs later meet. We maintain a single error bound for every live wire at a given level. The operation that restores this bound reads just the last column of a matrix, so its cost is independent of the subcircuit that produced the wire.

\subsection{Matrices and refreshing}
\label{sec:refresh}

We write $J_0 = G_{n+1}$ and $\theta_s = (s^T, 1) \in R^{1 \times (n+1)}$. A fresh GSW encryption~\cite{GSW13} of a bit $z \in \{0, 1\}$ under $s \in R^n$ draws independent uniform $A' \in R^{n \times w}$ and independent $e \leftarrow \chi^w$ and forms
\begin{equation}
  X_s(z) = \begin{pmatrix} A' \\ -s^T A' + e^T \end{pmatrix} + z J_0.
  \label{eq:gsw}
\end{equation}
We say $X \in R^{(n+1) \times w}$ \emph{represents} $z$ under $s$ with error bound $\beta$ if $\theta_s X = z \theta_s J_0 + \epsilon$ for an integer row $\epsilon$ with $\|\epsilon\|_\infty \le \beta$ modulo $q$. Fresh encryptions~\eqref{eq:gsw} have error bound $n$, and clear bits $z J_0$ have bound $0$. Whenever $\beta < q/4$, applying~\eqref{eq:read} to the last column of $X$ returns $z$. Indeed, the last column of $J_0$ is zero except for $q/2$ in its bottom entry, so the phase is $z q/2 + \epsilon_w$, and adding $q/4$ centers both cases strictly within their respective half-intervals.

\begin{lemma}[One gate and one refresh~\cite{GSW13,BV14}]
\label{lem:refresh}
Suppose $X, Y'$ represent $z, z'$ under $s$ with respective bounds $\beta_X, \beta_{Y'}$. Then $J_0 - X$ represents $1 - z$ with bound $\beta_X$, and $X \cD(Y')$ represents $zz'$ with bound $\beta_{Y'} + w\beta_X$. Moreover, given a last column $c' \in R^{n+1}$ readable with error $< q/4$ under an old key $s_{\mathrm{old}}$ and fresh encryptions under a new key $s_{\mathrm{new}}$ of all $M$ digits of $s_{\mathrm{old}}$, there is a deterministic public refresh procedure producing a representation of $\Read(s_{\mathrm{old}}, c')$ under $s_{\mathrm{new}}$ with error bound $2wn N_\Pi \le n^{405}$.
\end{lemma}

\begin{proof}
Subtraction gives the claim for complementation. For multiplication the order of the factors matters, since only the error of the left factor is multiplied by a digit matrix. Indeed,
\[
  \theta_s X \cD(Y') = z \theta_s Y' + \epsilon_X \cD(Y')
  = zz'\theta_s J_0 + z \epsilon_{Y'} + \epsilon_X \cD(Y'),
\]
and the binary-matrix bound of Section~\ref{sec:prelims} bounds $\|\epsilon_X \cD(Y')\|_\infty \le w\beta_X$.

In the refresh procedure, each product places the fresh selector on the left. We evaluate $\Pi$ from Lemma~\ref{lem:program} on the clear column bits of $c'$ and the digits of $s_{\mathrm{old}}$ encrypted under $s_{\mathrm{new}}$, following Brakerski and Vaikuntanathan~\cite{BV14}. A $5 \times 5$ array $V$ of matrices represents a permutation matrix, where $\pi \in S_5$ has a $1$ in position $(\pi(j), j)$ for each $j$. Starting with the clear identity matrix, we scan $\Pi$ backwards and multiply on the left. A constant instruction or a public column-bit query merely permutes the rows of $V$, leaving the error unchanged. If the instruction queries an encrypted key bit $Z$ representing $b \in \{0, 1\}$ with fresh error bound $n$ and offers choices $\pi_0, \pi_1$, the new entry at $(i, j)$ is
\begin{equation}
  (J_0 - Z)\cD\bigl(V_{\pi_0^{-1}(i), j}\bigr)
  + Z \cD\bigl(V_{\pi_1^{-1}(i), j}\bigr).
  \label{eq:perm-step}
\end{equation}
In this expression the old state errors have coefficients $1 - b$ and $b$, so exactly one old error survives, while the two selector errors add at most $2wn$ in magnitude (including repeated uses of the same ciphertext $Z$). No independence between intermediate errors is needed. After all $N_\Pi$ steps, entry $(2, 1)$ represents $\Read(s_{\mathrm{old}}, c')$ (since $\alpha(1) = 2$ and $1(1) = 1$) with error bound at most $2wn N_\Pi \le 2n^{404} \le n^{405}$.
\end{proof}

\subsection{The public string and shared-DAG circuit}
\label{sec:compiler}

The sender draws a fresh uniform seed $\omega \in \{0, 1\}^{2M}$ and $n + 1$ mutually independent uniform keys $s^{(0)}, s^{(1)}, \ldots, s^{(n)} \in R^n$. The public string $Y$ contains the following fields in order.
\begin{enumerate}
  \item the $m$ masked input bits $c = x \oplus \Pad_m(\omega)$,
  \item fresh encryptions~\eqref{eq:gsw} of all $2M$ bits of $\omega$ under $s^{(0)}$,
  \item for $j = 1, \ldots, n$ in order, fresh encryptions~\eqref{eq:gsw} under $s^{(j)}$ of all $M$ digits of $s^{(j-1)}$.
\end{enumerate}
Every matrix uses fresh independent coins, serialized in row-major order with the low-to-high digit convention of Section~\ref{sec:prelims}.

Key material flows in one direction along the chain
\[
  \omega \longrightarrow s^{(0)} \longrightarrow s^{(1)} \longrightarrow \cdots \longrightarrow s^{(n)}
\]
Each key encryption uses the next independently sampled key to encrypt digits of the preceding one. This makes the dependency graph acyclic and avoids a circular security assumption. Two independent draws from $R^n$ may still agree as strings. The probability of any such collision is at most $\binom{n+1}{2} q^{-n}$, which is negligible. The reverse order in Lemma~\ref{lem:remove-Y} depends only on the indices, even on this event. When we replace the matrices under $s^{(j)}$, all encryptions of its digits under $s^{(j+1)}$ have already been replaced by independent uniform matrices.

To transfer instructions in Section~\ref{sec:wide-transfer}, we need a Boolean circuit for the public computation itself. Its width and number of transitions will be
\[
  W = n^r M,\qquad L = n^{512}.
\]
A \emph{layered computation} starts at $y_0 \in \{0, 1\}^W$ consisting of $Y$ padded with zeros and a final $1$. For $i = 0, \ldots, L - 2$, transition $i$ maps $y_i$ to $y_{i+1} \in \{0, 1\}^W$ with last coordinate $1$. Transition $L - 1$ outputs a single bit. Each output coordinate is either a product $y_{i, j} y_{i, k}$ or a complemented product $1 - y_{i, j} y_{i, k}$ (supporting copying via the final $1$, as well as constants $0$ and $1$).

\begin{lemma}[Shared-DAG circuit compiler]
\label{lem:compiler}
From $p_g$, $C$, and the public parameters, one can deterministically construct a public map $\Col_C$ sending any bit string $Y$ of the prescribed length to $R^{n+1}$ such that
\[
  \Read\bigl(s^{(n)}, \Col_C(Y)\bigr) = C(x)
\]
on every real choice of coins. Each of the $w$ bits of $\Col_C(Y)$ is computed by a layered computation $F_j$ of width $W$ and $L$ transitions. The encoder forms $Y$ without knowing $C$, and the layered wiring is constructed without knowing $Y$.
\end{lemma}

\begin{proof}
We first bound the depth of the computation on plaintext bits, then account for the Boolean work of evaluating it on ciphertexts. The plaintext DAG on $(\omega, c)$ computes $C(c \oplus \Pad_m(\omega))$. Each internal node of the pad tree runs one copy of the expander from Lemma~\ref{lem:arith} with fixed $p_g$. Nodes at the same level run in parallel. There are fewer than $2m$ copies in a tree of depth $d_m \le ah$. The XOR unmasking layer feeds the original circuit $C$, retaining each gate of $C$ once regardless of fan-out. The depth is at most $48a h^2 + 1 + \lfloor n/16 \rfloor \le n/8$ by~\eqref{eq:working-range}, and the gate count is at most
\[
  2m n^{10} + m + n^{2a+1} \le n^{2a+12}.
\]

Each two-input truth table is the OR of up to four conjunctions of possibly negated literals (duplicating a single input for unary gates and using constants for missing terms). We implement binary OR as $\neg(\neg u \land \neg v)$. With two OR levels this uses depth at most $1 + 1 + 6 = 8$ and fewer than $32$ AND/NOT gates per truth table, giving normalized depth at most $n$. We arrange gates by dependency depth, copying earlier values as needed, and extend the output to exactly $n$ logical levels by copies. Across all $n$ levels, the total number of logical wire outputs (counting copies) is at most
\[
  n\bigl(32 n^{2a+12} + 2M + m + 2\bigr) \le n^{2a+15}.
\]

At level $0$ the encrypted computation starts with the seed encryptions from $Y$ and clear representations of $c$ and the constants. At each logical level $j \in [n]$, we evaluate every AND, NOT, copy or constant under $s^{(j-1)}$ and immediately refresh its last column to $s^{(j)}$ by Lemma~\ref{lem:refresh}, using the level-$j$ key encryptions in $Y$. Inductively each incoming wire at level $j$ has error at most $n^{405}$, so the error just before refresh satisfies
\[
  (1 + w)n^{405} \le n^{409} < \frac{q}{4}
\]
by $q \ge n^{64r}$ and~\eqref{eq:working-range}. Every refresh therefore reads the exact plaintext bit and restores the bound $n^{405}$ at each of the $n$ levels. The last column of the level-$n$ output satisfies $\Read(s^{(n)}, \Col_C(Y)) = C(c \oplus \Pad_m(\omega)) = C(x)$. Because all steps are fixed arithmetic operations, bit extractions, and row permutations, $\Col_C(Y)$ is well-defined on arbitrary strings $Y$ of the prescribed length.

It remains to express the \emph{public} evaluation as a Boolean circuit. Serial-carry addition or subtraction modulo $q$ (complementing the subtrahend with initial carry $1$) uses fewer than $100\ell$ AND/NAND gates using the constant $1$ (OR takes three NANDs and $\mathrm{XOR}(b, b') = \NAND(\NAND(b, u), \NAND(b', u))$ with $u = \NAND(b, b')$ is four NANDs), and word selection costs at most $100\ell$ gates. One ciphertext has $(n+1)w \le n^5$ words. Each entry of a gadget product sums at most $w$ masked words, taking at most $n^5 w (101\ell) \le n^{11}$ gates per matrix product, and matrix addition, subtraction, or clear-bit selection takes at most $100\ell n^5 \le n^{11}$ gates. Each permutation step~\eqref{eq:perm-step} updates $25$ entries with at most two gadget products, a complement, and an addition (or a clear row permutation), fitting in $n^{20}$ gates. The same bound covers a pre-refresh logical gate.

Hence one logical wire computation uses depth and size at most $(n^{400} + 3)n^{20} < n^{430}$. Running all wires at each level in parallel yields public depth at most $n^{431}$ and public size at most $n^{2a+445}$.

Each matrix in $Y$ occupies $(n+1)w\ell \le n^6$ bits, so
\[
  |Y| = m + (n + 2)M(n + 1)w\ell \le m + n^{10}.
\]
The layered public circuit carries forward the inputs and earlier gate values by copies alongside the permanent final $1$ (inserting extra zeros via $\NAND(1, 1)$). The required width is at most
\[
  n^a + n^{10} + n^{2a+445} + 2 < n^{4a+1024} M = W,
\]
and copy-padding to $L - 1 = n^{512} - 1$ transitions fits since $n^{431} + 1 \le L$, selecting the target bit of $\Col_C(Y)$ on transition $L - 1$. All bounds are polynomial for fixed $a$, and the wiring is deterministic.
\end{proof}

The compiled circuit is defined on every string of the prescribed length. This matters in the last hybrid, where the receiver will still evaluate the circuit even though the string no longer encodes an input. We can make that change only once the rest of the view can be generated without the evaluation coins.

\begin{lemma}[Removing the public evaluation string $Y$]
\label{lem:remove-Y}
Suppose an efficient context chooses $(C, x, z)$ after setup and before drawing the fresh coins of Section~\ref{sec:compiler}, and uses those fresh coins (the keys, seed, matrices $A'$, and errors in~\eqref{eq:gsw}) solely through $Y$ (while retaining the real setup, $C, x, C(x), z$, and additional independent coins). Then replacing $Y$ by a uniform bit string of the same length changes the acceptance probability by at most
\[
  2(n + 1)\adv_{\mathrm{DL}}(D_Y) + B_g\bigl(\delta + \adv_{\mathrm{DL}}(D_{\mathrm{tree}})\bigr).
\]
\end{lemma}

\begin{proof}
No matrix in the chain encrypts the last key. This lets us replace the encryption matrices in descending key order $j = n, n-1, \ldots, 0$. At step $j$, all encryptions of digits of $s^{(j)}$ under $s^{(j+1)}$ are already uniform (or absent for $j = n$). The reduction samples $s^{(0)}, \ldots, s^{(j-1)}$ and $\omega$ normally, computes $c = x \oplus \Pad_m(\omega)$ honestly, and knows every plaintext encrypted under $s^{(j)}$. Horizontally concatenating the unshifted top rows of all matrices under $s^{(j)}$ as the negative transpose of a DL challenge matrix (with at most $2Mw \le 2n^5 \le n^7$ rows) places the transposed challenge vector in the concatenated bottom row. Adding the known plaintext multiples of $J_0$ reproduces~\eqref{eq:gsw} on a real challenge and independent uniform matrices on a uniform challenge (since translating uniform entries by known messages preserves uniformity). The slot argument of Section~\ref{sec:prelims} yields the term $2(n + 1)\adv_{\mathrm{DL}}(D_Y)$.

Now every encryption matrix in $Y$ is uniform and independent of $\omega$, so $\omega$ appears solely inside $c = x \oplus \Pad_m(\omega)$. Applying Lemma~\ref{lem:pad} with XOR by the chosen $x$ and all subsequent processing folded into the test switches $c$ to uniform at cost $B_g(\delta + \adv_{\mathrm{DL}}(D_{\mathrm{tree}}))$, because XORing uniform bits with fixed $x$ is bijective. At this point the test has no encryption of the seed.
\end{proof}

\section{\texorpdfstring{T\kern.06em ransferring}{Transferring} One Instruction Bit Through a Wide Circuit}
\label{sec:wide-transfer}

A column-bit instruction presents the sender with two possible permutations. The receiver can compute which one is needed, but the sender sees only a digest of the bit computation $F_j$. We first treat a single bit of the instruction. The decoder knows $(p, F, Y)$ for a width-$W$, $L$-transition layered computation $F$. The sender knows $(p, Y)$, a short digest of $F$, and two private bits $K_0, K_1$. One message should convey $K_{F(Y)}$ without sending $Y$ again.

The receiver knows the entire state at each layer, whereas the sender has only a short digest of each transition. To relate their computations, we compress the state to a short vector of integers. Expanding in the reverse direction gives the receiver one row per wire, while the sender needs only the matrices in the digest. The next section treats the error in the resulting transition and the information lost on rounding.

Alongside $p_g$, $\Setup$ samples once, independently and uniformly, the public arrays
\[
  H \in \{0, 1\}^{M \times t},\qquad
  A \in R^{n \times M^2},\qquad
  B_{jk} \in R^{M \times n}\ (j \in [t],\, k \in [M]),\qquad
  P \in R^{n \times 2M},
\]
reused across all layers, bits, and transfers. Together with $p_g$, these form the CRS $p$. The parameters for compression and rounding are
\[
  T = t^r,\qquad E = n^{12r},\qquad p_* = 2^{16rh},\qquad \Delta = 2^{48rh},\qquad q = p_*\Delta.
\]

\begin{lemma}[Binary matrix sample]
\label{lem:bin-sample}
Given the public binary matrix $H \in \{0,1\}^{M \times t}$, a column $H^T z + \epsilon$ with independent uniform $z \in R^M$ and independent $\epsilon \leftarrow \chi^t$ admits a single-slot replacement by a uniform column in $R^t$ under Assumption~DL, even when the context sees $H$ before choosing offsets or auxiliary data.
\end{lemma}

\begin{proof}
We need the binary matrix to be public before the context chooses its offsets. The reduction uses the first $t \le n^7$ rows $D'$ of the DL matrix to form $H = \cD((D')^T)$. As $q = 2^\ell$ is a power of two, digit decomposition is bijective. Thus $H$ is uniform binary and $D' = H^T G^T$. The reduction draws an independent uniform $z_0 \in R^M$ and adds $H^T z_0$ to the challenge vector. In the real case the result is $H^T z + \epsilon$, where $z = G^T s + z_0$ is uniform conditional on $(H, s)$ and independent of $\epsilon$. In the uniform case the shift preserves uniformity conditional on $(H, z_0)$. Since the reduction embeds $H$ before running the context, it can generate all other independent samples under $H$ locally.
\end{proof}

\subsection{Expansion from a compressed layer}
\label{sec:expansion}

We split the binary vector $y \in \{0, 1\}^W$ into consecutive groups of length $t = nM$. Each group yields $M$ nonnegative integers upon multiplication by $H$. The concatenated outputs form the input to the next step, with all arithmetic over the integers. The result after $r$ steps is $J(y) \in \Zring_{\ge 0}^M$. After $d$ steps the length is $n^{r-d}M$, which is divisible by $t$ for $d < r$. Every intermediate integer entry and every row sum of the linear map $J$ is bounded by $T = t^r \le n^{3r}$.

For endpoints $s, s' \in R^n$, we draw independent uniform secrets $\rho_0, \ldots, \rho_{r-1} \in R^n$, set $\rho_r = s'$, and sample fresh independent $\chi$ errors (reusing an entry only at identical indices within one expansion). We split $A$ into $M$ blocks $A_\nu \in R^{n \times M}$ ($\nu \in [M]$) and define the $M$-row root
\begin{equation}
  h_\nu = s^T A_\nu + J(y)_\nu \psi(\rho_0) + e_\nu^T \qquad (\nu \in [M]),
  \label{eq:root}
\end{equation}
denoting by $h^0$ the same root with its middle term omitted. For $d = 0, \ldots, r - 1$, the token $E_d$ has entries ($u, j \in [t]$, $k \in [M]$)
\begin{equation}
  E_d[u, j, k] = -H_{:, u}^T(B_{jk}\rho_d + \eta_{d, j, k})
    + \epsilon_{d, u, j, k} + \1_{u = j}\psi(\rho_{d+1})_k,
  \label{eq:token}
\end{equation}
where each $\eta_{d, j, k} \in \Zring^M$. Each token $E_d$ is reused across all groups at depth $d$ and does not depend on $y$.

\begin{lemma}[Expansion]
\label{lem:expansion}
From $p$ alone one can deterministically compute matrices $U_j \in R^{n \times M}$ ($j \in [W]$) such that from $(p, y)$, the root~\eqref{eq:root}, and the tokens~\eqref{eq:token}, one computes rows
\[
  v_j = s^T U_j + y_j \psi(s') + \xi_j^T,\qquad \|\xi_j\|_\infty \le n^{8r+7}.
\]
\end{lemma}

\begin{proof}
The decoder knows the values in the compression tree. It can therefore recompute that tree from $y$ and traverse it backwards, starting with~\eqref{eq:root} and the public blocks $A_\nu$. For a group at reverse depth $d$, let $x' \in \Zring_{\ge 0}^t$ denote its children and $z = H x' \in \Zring_{\ge 0}^M$ its parents. The induction hypothesis for the parent entries is
\[
  v_{\nu, l} = s^T U_{\nu, :, l} + z_\nu \psi(\rho_d)_l + \xi_{\nu, l} \qquad (\nu, l \in [M]).
\]
Let $D_{jk}[\nu, l] \in \{0, 1\}$ be the $l$-th digit of row $\nu$ of $B_{jk}$ in the order of $\psi$, so $\sum_l D_{jk}[\nu, l]\psi(\rho_d)_l = (B_{jk}\rho_d)_\nu$. The update for a child is
\[
  v'_{j, k} = \sum_{\nu, l} D_{jk}[\nu, l]\, v_{\nu, l} + \sum_{u=1}^t x'_u E_d[u, j, k],
  \qquad
  U'_{j, :, k} = \sum_{\nu, l} D_{jk}[\nu, l]\, U_{\nu, :, l}.
\]
Because $z = H x'$, the cross terms $z^T B_{jk}\rho_d$ and $-(x')^T H^T B_{jk}\rho_d$ cancel, leaving $s^T U'_{j, :, k} + x'_j \psi(\rho_{d+1})_k$ plus the error
\[
  \sum_{\nu, l} D_{jk}[\nu, l]\,\xi_{\nu, l} - z^T \eta_{d, j, k} + \sum_{u=1}^t x'_u \epsilon_{d, u, j, k}.
\]
The maximum error $\beta_d$ satisfies $\beta_{d+1} \le M^2 \beta_d + t T (M + 1) n \le n^4 \beta_d + n^{3r+7}$ using $M + 1 \le n^3$ and $z_\nu, x'_u \le T$. From $\beta_0 \le n$, induction with $n^4 + 1 \le n^5$ gives $\beta_d \le n^{3r+7+5d}$, so $\beta_r \le n^{8r+7}$. The recursion for $U'$ uses only $p$ and the fixed group structure.
\end{proof}

\subsection{The digest of a transition}
\label{sec:digest}

Each transition multiplies two wire values or complements their product. Two expansions sharing the middle secret will let us form these products and cancel that secret. The remaining term carries the information needed to start the next layer.

Consider one weak copy carrying bits $k_0, k_1 \in \{0, 1\}$. We use $i$ for the layer, $d$ for the expansion step within it and $\nu$ in~\eqref{eq:root} for the parent row. For analysis only, let $y_i$ be the true layer states of $F$ on $Y$, write $b = F(Y)$, and define
\[
  g_i = J(y_{i+1}) \quad (0 \le i < L - 1),\qquad g_{L-1} = (b).
\]
In each layer $i \in \{0, \ldots, L - 1\}$, we draw fresh independent uniform $s_0, s_1, s_2 \in R^n$ and form two expansions (indexed by $\gamma = 0, 1$, with independent internal secrets) on $y_i$ with endpoints $(s_0, s_1)$ and $(s_1, s_2)$. We write the root pair as $h_i$ (with zero-term version $h_i^0$) and denote the initial internal secrets by $\rho_{i, 0, 0}, \rho_{i, 1, 0}$. The payload and public matrix are
\[
  a_i = \bit(\rho_{i+1, 0, 0}) \mathbin{\Vert} \bit(\rho_{i+1, 1, 0}),\quad P_i = P \quad (i < L - 1),
  \qquad
  a_{L-1} = (k_1 - k_0),\quad P_{L-1} = P_{:, 1},
\]
where the payload vector $a_i$ is distinct from the class parameter $a$, $\Vert$ denotes vertical concatenation and $k_1 - k_0 \in \{-1, 0, 1\}$ is a signed integer. With independent fresh errors $e_i$, the payload row is
\begin{equation}
  b_i = s_2^T P_i + \Delta a_i^T + e_i^T.
  \label{eq:payload}
\end{equation}
The \emph{full block} of layer $i$ comprises $h_i$, both token lists, and $b_i$. These blocks serve only in the analysis, since the sender never computes $y_i$ for $i > 0$.

\begin{lemma}[Hashed transition]
\label{lem:transition}
From $(p, F)$ alone one deterministically computes a list of matrices $V_{i, l} \in R^{n \times M}$ for each layer $i$ and each coordinate $l$ of $g_i$; concatenating these lists forms the digest of $F$. From the full block of layer $i$ and $(p, F, Y)$ the decoder computes $v_i$, while from the digest, $p$, and its coins the sender computes $u_i$, satisfying
\begin{equation}
  v_i - u_i = \Delta g_i a_i^T + \varepsilon_i \pmod{q},\qquad \|\varepsilon_i\|_\infty \le E,
  \label{eq:transition}
\end{equation}
where $v_i, u_i, \varepsilon_i$ have shape $M \times 2M$ for $i < L - 1$ and $1 \times 1$ for $i = L - 1$.
\end{lemma}

\begin{proof}
To separate the public part of a product from its wire values, we suppress the layer index $i$ and write $v_j^0, v_k^1$ for the rows of Lemma~\ref{lem:expansion} with shared public matrices $U_j^0, U_k^1$. For a product of wire bits $j, k$, the relevant rows and matrices are
\[
  w_{jk} = -v_j^0 \cD(U_k^1) + y_{i, j} v_k^1,\qquad V_{jk} = -U_j^0 \cD(U_k^1).
\]
By $G \cD(U_k^1) = U_k^1$, the terms $-y_{i, j}\psi(s_1)\cD(U_k^1)$ and $y_{i, j} s_1^T U_k^1$ cancel, leaving $s_0^T V_{jk} + y_{i, j} y_{i, k}\psi(s_2)$ with error at most $(M + 1)n^{8r+7}$. For a complemented product we subtract this row from the row for the product of the two constant-$1$ positions, giving error bound $2(M + 1)n^{8r+7} \le n^{8r+11}$. We apply the linear map $J$ modulo $q$ to the output rows and public matrices for $i < L - 1$ (or retain the single output row and matrix at $i = L - 1$). By the row-sum bound $T \le n^{3r}$,
\[
  w_l = s_0^T V_{i, l} + g_{i, l}\psi(s_2) + \tau_l^T,\qquad \|\tau_l\|_\infty \le n^{11r+11}.
\]
Setting $v_{i, l} = g_{i, l} b_i - w_l \cD(P_i)$ and $u_{i, l} = -s_0^T V_{i, l}\cD(P_i)$ cancels $g_{i, l} s_2^T P_i$, leaving $\Delta g_{i, l} a_i^T$ plus error $g_{i, l} e_i^T - \tau_l^T \cD(P_i)$ bounded by $nT + M n^{11r+11} \le n^{11r+14} \le n^{12r} = E$ (since $r \ge 1028 \ge 14$).
\end{proof}

The payload of one layer encodes the initial internal secrets of the next. Replacing that payload first lets us treat the later layer without supplying any additional information about the secret.

\begin{lemma}[Full-block replacement]
\label{lem:fullblock}
Given $p$ and efficiently chosen $(F, Y, k_0, k_1)$ with auxiliary data, a list of full blocks with fresh coins can be replaced by independent uniform arrays of the same shapes using
\[
  L\bigl(3 + 2r(1 + tM)\bigr)
\]
DL slots, provided the context uses those fresh coins only through the blocks. Other independent copies under the same setup can be generated locally by the reduction.
\end{lemma}

\begin{proof}
The order of the hybrids follows the occurrences of the secrets. We proceed in increasing layer order $i = 0, \ldots, L - 1$, handling expansion $0$ before expansion $1$. In each expansion the reduction replaces~\eqref{eq:root} by a uniform array, using $A$ as the transposed DL matrix prefix and sampling $\rho_0$ locally. In expansion $0$, $s_0$ occurs nowhere else in the full blocks. By the time we reach expansion $1$, the tokens of expansion $0$ that use $s_1$ are already uniform.

Within~\eqref{eq:token} we proceed in increasing depth $d = 0, \ldots, r - 1$. Stacking the $B_{jk}$ vertically gives a uniform matrix of $tM^2$ rows. The reduction replaces the entire stack $B_{jk}\rho_d + \eta_{d, j, k}$ by uniform in $1$ DL slot. Every earlier occurrence of $\rho_d$, whether in $E_{d-1}$, in~\eqref{eq:root} or in layer $i - 1$'s payload~\eqref{eq:payload}, has already been replaced by uniform data. The reduction knows $\rho_{d+1}$ locally.

For each $(j, k)$ independently, the column before the indicator term now has the form $-H^T z + \epsilon$ for uniform $z \in R^M$. Lemma~\ref{lem:bin-sample} replaces this column in $1$ slot, with the offset known until the replacement. The cost per token is therefore $1 + tM$ slots.

After both expansions, $s_2$ appears only in~\eqref{eq:payload}. The reduction embeds the transposed DL matrix as $P_i$ (sampling unused columns of $P$ independently for $i = L - 1$) and replaces~\eqref{eq:payload} by uniform using the locally known payload $a_i$. This totals $2 + 2r(1 + tM) + 1$ slots per layer. Each challenged matrix is embedded before the chooser runs. Every row count is at most $\max(M^2, tM^2, t, 2M) \le n^7$, and every slot has real-to-uniform orientation.
\end{proof}

\section{Checked Rounding and Coding}
\label{sec:rounding}

The transition identity gives a noisy multiple of the payload. At an intermediate layer the receiver uses an integer difference of rounded values to reconstruct the next root. At the last layer a congruence suffices to recover a bit. This difference accounts for the two tests below. In either case the decoder may erase a copy, but the ciphertext still contains every field of that copy.

We apply $Q(z) = \lfloor [z]_q / \Delta \rfloor \in \{0, \ldots, p_* - 1\}$ entrywise. For an $M \times 2M$ integer matrix $D'$, let $\cR(D')$ be a pair of $M \times M$ matrices over $R$ formed by splitting each row into two length-$M$ halves and applying $d' \mapsto (Gd')^T G$ to each half as a column. Then $\cR$ is additive over the integers into $R$, and for every $i < L - 1$,
\begin{equation}
  \cR(g_i a_i^T) = h_{i+1} - h_{i+1}^0,
  \label{eq:lift}
\end{equation}
because $G\bit(\rho) = \rho$ reconstructs both $J(y_{i+1})_l \psi(\rho_{i+1, j, 0})$ terms of~\eqref{eq:root}.

\subsection{A weak copy}
\label{sec:weak-copy}

The sender draws all coins of Section~\ref{sec:digest}. It computes $h_0$ from padded $Y$ and the roots $h_i^0$ for $i > 0$ with their middle terms omitted, together with all tokens, all $b_i$ and all $u_i$. The sender draws independent uniform shifts $D_i$ over $R$ of the same shapes as $v_i$. The message consists of $h_0$, all tokens, all $b_i$, all $D_i$, and the links
\begin{equation}
\begin{aligned}
  \lambda_i &= h_{i+1}^0 - \cR\bigl(Q(u_i + D_i)\bigr) && (i < L - 1),\\
  \lambda_{L-1} &= Q(u_{L-1} + D_{L-1}) - k_0 \pmod{p_*}. &&
\end{aligned}
\label{eq:links}
\end{equation}
No sender formula depends on $y_i$ for $i > 0$.

The decoder evaluates $y_0, \ldots, y_{L-1}$ of $F$ on $Y$. Starting from $h_0$, it computes $v_i$ via Lemma~\ref{lem:transition} from its recovered roots, tokens, and $b_i$, forms $Z_i = v_i + D_i$, and tests every entry $z$ of $Z_i$ against the conditions
\begin{equation}
  E \le [z]_q \bmod \Delta < \Delta - E,
  \qquad
  Q(z) \ge T \text{ if } i < L - 1.
  \label{eq:check}
\end{equation}
The quotient test $Q(z) \ge T$ prevents wraparound at the intermediate layers $i < L - 1$. The terminal layer $L - 1$ needs only the remainder test. Failure of any required test erases the copy. On success the decoder obtains the next root pair as $\lambda_i + \cR(Q(Z_i))$ for $i < L - 1$. At layer $L - 1$ it outputs $Q(Z_{L-1}) - \lambda_{L-1} \pmod{p_*}$, erasing if this value lies outside $\{0, 1\}$. The latter erasure never occurs on a real passing copy.

\begin{lemma}[Two uses of rounding]
\label{lem:rounding}
If $v - u = \Delta l + e \pmod{q}$ with $|e| \le E$ and $z = v + D$ passes the remainder test in~\eqref{eq:check}, then
\[
  Q(u + D) \equiv Q(z) - l \pmod{p_*}.
\]
If moreover $0 \le l \le T$ and $Q(z) \ge T$, then $Q(u + D) = Q(z) - l$ holds over the integers in $\{0, \ldots, p_* - 1\}$.
\end{lemma}

\begin{proof}
The only way the error can affect the quotient is by moving the remainder across a boundary. Write $[z]_q = \Delta j + f$ with $0 \le j < p_*$ and $0 \le f < \Delta$. Then $u + D \equiv \Delta(j - l) + (f - e) \pmod{q}$. The remainder test implies $0 \le f - e < \Delta$, proving the congruence modulo $p_*$ since $q = p_*\Delta$. When $0 \le l \le T$ and $j \ge T$, we have $0 \le j - l \le p_* - 1$, so the congruence is an integer equality.
\end{proof}

The decoder may stop at the first failed check. The simulator must still account for the rest of the message. We therefore describe the randomness in terms of the residues that would be inspected if the decoder continued with the true roots at every layer.

\begin{lemma}[Entire transcript, including failures]
\label{lem:transcript}
In a real weak copy there is a change of coordinates under which the pass event is independent of every full block, public array, and payload, with exact pass probability
\begin{equation}
  \bigl((1 - 2E/\Delta)(1 - T/p_*)\bigr)^{2M^2(L-1)}(1 - 2E/\Delta).
  \label{eq:pass-prob}
\end{equation}
The erasure probability is at most $2^{-24}$. On passing, decoding returns $k_b$, and in the new coordinates the passing transcript is determined solely by the full blocks, $(p, F, Y)$, the new uniform coins, and $k_b$.
\end{lemma}

\begin{proof}
For the analysis we generate every full block from the true layer states, including those past a failure, and compute $v_i^*$ via Lemma~\ref{lem:transition} on those true roots. We sample independent uniform $Z_i^*$ of the shift shapes and define $D_i = Z_i^* - v_i^*$. Conditional on all full-block coins and inputs, this translates a product of uniform measures on a finite group, hence is an exact reparametrization. The candidate pass event is that all entries of all $Z_i^*$ satisfy~\eqref{eq:check}.

As long as recovered roots equal the true $h_i$, we have $Z_i = Z_i^*$. At any passing intermediate layer $i < L - 1$, the entries of $g_i a_i^T$ lie in $[0, T]$, so~\eqref{eq:transition}, Lemma~\ref{lem:rounding}, and~\eqref{eq:lift} give
\[
  \lambda_i + \cR\bigl(Q(Z_i^*)\bigr)
  = h_{i+1}^0 + \cR(g_i a_i^T) = h_{i+1}.
\]
By induction the decoder has the true roots up to the first failure, or through all layers if none occurs. At layer $L - 1$, the signed integer $l = b(k_1 - k_0) \in \{-1, 0, 1\}$ gives $Q(Z_{L-1}^*) - \lambda_{L-1} \equiv k_0 + l = k_b \pmod{p_*}$. Hence the candidate event coincides exactly with decoding without erasure. On this event the links satisfy
\begin{equation}
  \lambda_i = h_{i+1} - \cR\bigl(Q(Z_i^*)\bigr) \quad (i < L - 1),
  \qquad
  \lambda_{L-1} = Q(Z_{L-1}^*) - k_b \pmod{p_*}.
  \label{eq:sim-links}
\end{equation}

For a uniform $z \in R$, the quotient $Q(z)$ and remainder $[z]_q \bmod \Delta$ are independent uniform on $\{0, \ldots, p_* - 1\}$ and $\{0, \ldots, \Delta - 1\}$, with $\Delta - 2E > 0$ and $p_* - T > 0$ (since $\Delta \ge n^{48r}$, $p_* \ge n^{16r}$, $E = n^{12r}$, $T \le n^{3r}$). Independence yields~\eqref{eq:pass-prob}. By the union bound and $r \ge 1024$, the erasure probability is at most
\[
  \bigl(2M^2(L - 1) + 1\bigr)\left(\frac{2E}{\Delta} + \frac{T}{p_*}\right)
  \le n^{518}\bigl(2n^{-36r} + n^{-13r}\bigr)
  \le 3n^{518 - 13r}
  \le 2^{-24}.
\]
Thus each flag depends only on the independent uniform coins $Z_i^*$.
\end{proof}

On a passing copy, the selected bit suffices to form the last link. On an erasure, we allow the simulator both bits of that copy. This distinction will let us retain the true distribution of failed messages and later remove the extra information by sharing.

\begin{lemma}[Simulation allowing exposure on erasures]
\label{lem:exposed-sim}
Consider polynomially many weak copies under the same CRS $p$ with jointly efficiently generated functions, public inputs, payloads, and auxiliary data fixed before the independent copy coins. Sampling all $Z_i^*$ independently and uniformly first, there is an efficient simulator needing only the selected bit on passing copies and both bits on erasing copies whose messages and erasure flags are computationally indistinguishable from the real ones under Assumption~DL, using at most the slots of Lemma~\ref{lem:fullblock} per copy.
\end{lemma}

\begin{proof}
The change of variables in Lemma~\ref{lem:transcript} determines the flags for all copies before any blocks have to be simulated. For an erasing copy the simulator generates genuine full blocks from both bits, computes every $v_i^*$, sets $D_i = Z_i^* - v_i^*$ and evaluates~\eqref{eq:links} for every link, including those past the first failure. This gives the exact real distribution on erasing copies.

For a passing copy we first write the links as in~\eqref{eq:sim-links}. This exact substitution removes every occurrence of $u_i$ and $h_{i+1}^0$. The only remaining use of the copy's fresh block coins is through its full blocks, as required by Lemma~\ref{lem:fullblock}. We can now replace those blocks by independent uniform arrays. The simulator still computes $v_i^*$ from these arrays and $(p, F, Y)$, sets $D_i = Z_i^* - v_i^*$ and outputs~\eqref{eq:sim-links}, transmitting only the first root directly.

The reduction reserves slots for all copies in advance. The pre-sampled $Z_i^*$ tell it which slots belong to erasing copies. In each such slot it runs the same computation on the two sides of the challenge. The decision to skip a replacement therefore requires no conditioning of Assumption~DL on success or on the location of a failure.
\end{proof}

\subsection{Coding away the exposed rows}
\label{sec:coding}

Sharing both bits with the same random binary matrix leads to two sufficient rank conditions. On the surviving rows, full column rank lets the decoder recover the selected bit. On the erased rows, full row rank of the last columns lets the random mask hide the other bit even given the entire selected codeword.

\begin{theorem}[Adaptive bit transfer]
\label{thm:transfer}
Using the digest of Lemma~\ref{lem:transition}, a single message transfers $K_b$ ($b = F(Y)$) with decoding error at most $2^{-4n} + 2^{1 - 6n}$. The message is simulatable from $(p, F, Y, K_b)$ alone using the DL slots of $8n$ weak copies plus statistical distance at most $2^{-4n} + 2^{-n/2}$. These bounds compose additively over polynomially many transfers under a common setup with jointly sampled input data and arbitrary retained state fixed before the fresh transfer coins.
\end{theorem}

\begin{proof}
\emph{Construction.} The sender draws a uniform matrix $S \in \Ftwo^{8n \times (n+1)}$ and independent uniform columns $R_0, R_1 \in \Ftwo^n$. It computes $c_j = S(K_j, R_j^T)^T \in \Ftwo^{8n}$ ($j = 0, 1$) and sends $S$ and $8n$ independent weak copies, row $u$ carrying $(c_{0, u}, c_{1, u})$. The decoder collects the set $I \subseteq [8n]$ of nonerased copies, solves $S_I x' = (c_b)_I$ over $\Ftwo$ by Gaussian elimination (at most $8n(n + 1)$ row additions on $n + 2$ bits), and returns the first coordinate of the unique solution (or $0$ if there is no unique solution).

\emph{Correctness.} Let $B = [8n] \mathbin{\backslash} I$ be the erased set. By Lemma~\ref{lem:transcript}, $B$ is independent of $(S, R_0, R_1)$ and the inputs, with independent flags each occurring with probability at most $2^{-24}$. Any set $|B| > n/2$ contains a subset of size $\lfloor n/2 \rfloor + 1$ out of at most $2^{8n}$ subsets, so
\[
  \Pr[|B| > n/2] \le 2^{8n}(2^{-24})^{n/2} = 2^{-4n}.
\]
For any fixed $B$ with $|B| \le n/2$, we have $|I| \ge 7n$. Each nonzero vector in $\Ftwo^{n+1}$ has fair dot product with a uniform row of $S$, so a union bound gives
\[
  \Pr[\ker S_I \ne \{0\} \mid B] \le 2^{n + 1 - |I|} \le 2^{1 - 6n}.
\]
When $\ker S_I = \{0\}$, the surviving shares recover $(K_b, R_b^T)^T$ uniquely by Lemma~\ref{lem:transcript}.

\emph{Simulation.} The simulator from Lemma~\ref{lem:exposed-sim} initially uses the true codewords $c_0, c_1$ at the positions allowed by the flags. We fix the pre-sampled shift coins $Z_i^*$ and suppose $|B| \le n/2$. Every nonempty linear combination of rows of the last $n$ columns $S_{B, \mathrm{mask}}$ of $S_B$ consists of $n$ independent fair bits, so a union bound yields
\[
  \Pr\bigl[\operatorname{rank}(S_{B, \mathrm{mask}}) < |B| \mid B\bigr]
  \le (2^{|B|} - 1)2^{-n} \le 2^{-n/2}.
\]
On full row rank $|B|$, Gaussian elimination produces one pivot per row, so each vector in $\Ftwo^{|B|}$ has exactly $2^{n - |B|}$ preimages under $R_{1-b} \mapsto S_{B, \mathrm{mask}} R_{1-b}$. Conditional on $(S, c_b, \{Z_i^*\})$ and all prior data, the exposed slice $(c_{1-b})_B$ is therefore uniform over $\Ftwo^{|B|}$ independently of $K_{1-b}$, and its distribution is unchanged when $K_{1-b}$ is replaced by $0$.

The simulator samples $(S, R_0, R_1)$ using $K_b$ and a dummy $0$ for the unchosen bit, then runs Lemma~\ref{lem:exposed-sim}'s simulator. The change adds statistical distance at most $2^{-4n} + 2^{-n/2}$. For polynomially many transfers we invoke Lemma~\ref{lem:exposed-sim} jointly first and sum the statistical exception bounds.
\end{proof}

\section[The Scheme and Proof of Theorem~\ref*{thm:main}]{The Scheme and Proof of Theorem~\ref{thm:main}}
\label{sec:scheme}

The encoder knows which instructions the terminal key selects, and the receiver can compute which instructions the column selects. The transfers hide the unused choices. For the selected instructions, the simulator knows only the product it must reproduce. Kilian randomization makes this enough. We first quantify the cost of drawing its permutations in bounded time.

We index the $120$ permutations of $S_5$ in fixed lexicographic order using $7$-bit integers $\{0, \ldots, 119\}$. A \emph{bounded permutation sampler} draws $n$ independent uniform $7$-bit integers and returns the first value below $120$, or the identity $1$ if all $n$ draws are at least $120$. Each valid permutation is accepted first at step $j$ with equal probability $(8/128)^{j-1}/128$, so conditional on acceptance the output is exactly uniform. The fallback probability is $(8/128)^n = 16^{-n}$. Coupling on successful draws bounds the statistical distance of $v'$ independent draws from exact uniform $S_5^{v'}$ by $v' \cdot 16^{-n}$.

\begin{lemma}[Kilian randomized instructions~\cite{Kil88}]
\label{lem:kilian}
Fix a nonempty list $P_1, \ldots, P_N \in S_5$ with product $P_\circ = P_1 \cdots P_N$. Put $R_0 = R_N = 1$ and draw $R_1, \ldots, R_{N-1} \in S_5$ independently and uniformly. Then
\[
  T_i = R_{i-1}^{-1} P_i R_i \qquad (i = 1, \ldots, N)
\]
is uniformly distributed among all lists in $S_5^N$ having product $P_\circ$.
\end{lemma}

\begin{proof}
Adjacent masks telescope to $T_1 \cdots T_N = P_\circ$. Conversely, any prefix $(T_1, \ldots, T_{N-1}) \in S_5^{N-1}$ uniquely determines $R_i = P_i^{-1} R_{i-1} T_i$ ($1 \le i \le N - 1$) and forces $T_N = (T_1 \cdots T_{N-1})^{-1} P_\circ$, establishing a bijection on $S_5^{N-1}$ (including $N = 1$).
\end{proof}

\subsection{Algorithms and correctness}
\label{sec:algorithms}

The query type of each instruction is public. A key query therefore needs just one permutation rank in the ciphertext. For a column query the encoder prepares both possible ranks and lets the same column bit select every bit of the rank.

\begin{itemize}
  \item $\Setup(1^n)$: Sample $p_g$ (Section~\ref{sec:prg}) and $(H, A, \{B_{jk}\}, P)$ (Section~\ref{sec:wide-transfer}). Public $(n, a)$ fix all dimensions.
  \item $\Compress(p, C)$: Form the $w$ layered bit computations $F_j$ of Lemma~\ref{lem:compiler} and concatenate their digests from Lemma~\ref{lem:transition} in column-entry order and low-to-high digit order.
  \item $\Enc(p, d, x)$: Generate $Y$ as in Section~\ref{sec:compiler}, retaining $s^{(n)}$. Using the fixed program $\Pi$ of Lemma~\ref{lem:program}, draw $N_\Pi - 1$ intermediate masks $R_1, \ldots, R_{N_\Pi - 1}$ with the bounded permutation sampler ($R_0 = R_{N_\Pi} = 1$). For each instruction $i \in [N_\Pi]$:
  \begin{itemize}
    \item if instruction $i$ is constant or queries a bit of $s^{(n)}$, send the $7$-bit rank of $R_{i-1}^{-1} P_i R_i$ directly;
    \item if instruction $i$ queries column bit $j \in [w]$, form the two $7$-bit ranks of $R_{i-1}^{-1} P_i(b) R_i$ ($b = 0, 1$) and run seven independent instances of Theorem~\ref{thm:transfer} (one per bit position) using the digest for $F_j$ and public input $Y$.
  \end{itemize}
  Transmit $Y$ once followed by these records in instruction order, zero-padded to $m + n^{950}$ bits. The encoder never inspects $C$ and needs no receiver feedback.
  \item $\Dec(p, C, ct)$: Parse $Y$ and the instruction records deterministically using public dimensions and $m$. Evaluate all $F_j$ on $Y$, recover the direct and transferred $7$-bit ranks via Theorem~\ref{thm:transfer}, convert valid ranks to permutations in $S_5$, and multiply in list order. Return $1$ if the product equals $\alpha$, and $0$ otherwise (including on any invalid rank $\ge 120$ or malformed length).
\end{itemize}

\paragraph{Correctness.}
Whenever all at most $7N_\Pi$ bit transfers succeed, the recovered list is the exact Kilian-masked version of the selected instructions (even if the bounded sampler falls back), so its product telescopes to $\alpha^{C(x)}$ by Lemmas~\ref{lem:program} and~\ref{lem:compiler}. By Theorem~\ref{thm:transfer} and the union bound, the decoding error for every setup and valid choice is at most
\[
  7N_\Pi\bigl(2^{-4n} + 2^{1 - 6n}\bigr),
\]
which is negligible by Section~\ref{sec:prelims}.

\subsection{Adaptive encoder simulation}
\label{sec:sim-proof}

Two dependencies determine the order of the hybrids. As long as a transfer depends on both candidate instructions, the product of the selected list does not describe everything the receiver sees. Even after we simulate the transfers, the selected list still involves the terminal key. Randomizing the list conditional on its product removes this last direct use of the key.

\paragraph{Simulator.}
On $(p, C, m, y)$, $\Sim$ draws a uniform bit string $Y$ of the length in Lemma~\ref{lem:compiler} and computes the choices $F_j(Y)$. It uses the bounded permutation sampler to draw $N_\Pi - 1$ permutations and forces the last permutation so that the ordered product equals $\alpha^y$. Using these as the selected instructions, it outputs direct $7$-bit ranks for constant and key-bit instructions and invokes Theorem~\ref{thm:transfer}'s simulator independently on the seven rank bits with $(p, F_j, Y)$ for every column-bit instruction, zero-padding to $m + n^{950}$ bits.

\paragraph{Proof of adaptive simulation.}
Fix any classical two-stage polynomial-time adversary from Section~\ref{sec:conventions} (leaving the distribution of $p$ and stage one unchanged). Set
\[
  N_t = 7N_\Pi,\qquad J_t = 8n N_t L\bigl(3 + 2r(1 + tM)\bigr).
\]
\begin{enumerate}
  \item \emph{Simulate all bit transfers.} Keeping the real keys, $Y$, and bounded masks, jointly replace all at most $N_t$ bit transfers by Theorem~\ref{thm:transfer}'s simulator on their actual selected bits. All payload pairs, functions $F_j$, direct ranks, and retained state $z$ are determined before the fresh transfer coins. Reserving $8n$ copies per possible rank bit (using empty slots on direct instructions) and ordering each copy's slots by Lemma~\ref{lem:fullblock} while skipping erasing copies via Lemma~\ref{lem:exposed-sim}, the reduction $D_t$ chooses its slot and embedded public matrix before stage one. The distinguishing gap is at most
  \[
    2J_t \adv_{\mathrm{DL}}(D_t) + N_t\bigl(2^{-4n} + 2^{-n/2}\bigr).
  \]
  No unselected instruction information remains.
  \item \emph{Replace the masked instruction list.} Switch the $N_\Pi - 1$ bounded mask draws to exact uniform on $S_5$ (statistical cost at most $N_\Pi 16^{-n}$). Given the real evaluation coins and $Y$, Lemmas~\ref{lem:program} and~\ref{lem:compiler} fix the selected product to $\alpha^{C(x)}$. By Lemma~\ref{lem:kilian}, drawing the first $N_\Pi - 1$ selected instructions $T_1, \dots, T_{N_\Pi - 1}$ uniformly and setting the last to $T_{N_\Pi} = (T_1 \cdots T_{N_\Pi - 1})^{-1}\alpha^{C(x)}$ (with the empty prefix product equal to the identity when $N_\Pi = 1$) yields the identical distribution, preserved by the transfer simulators. Switch this prefix sampler back to bounded time (cost at most $N_\Pi 16^{-n}$). All evaluation coins now enter the view solely through $Y$.
  \item \emph{Replace $Y$ by uniform.} Apply Lemma~\ref{lem:remove-Y}. The reduction runs stage one to obtain $(C, x, z)$, computes $C(x)$ directly, and on whichever string $Y$ it receives, computes the public choice bits $F_j(Y)$ on that very string $Y$, draws the forced-product instruction list for $C(x)$, and simulates all transfers. Crucially, Lemma~\ref{lem:compiler} defines $F_j(Y)$ on all strings $Y$, without requiring a uniform $Y$ to be a valid encryption. In the pad-tree stage, $D_{\mathrm{tree}}$ embeds $D_0$ before stage one, generates all evaluation matrices as uniform bits, and uses its pad challenge solely to form $c$; the circuit $C$ may depend arbitrarily on $(D_0, U, v)$ throughout.
\end{enumerate}

The final hybrid is identically $\Sim(p, C, m, C(x))$. Summing all gaps gives total distinguishing advantage at most
\begin{equation}
\begin{aligned}
  &2J_t \adv_{\mathrm{DL}}(D_t)
  + 2(n + 1)\adv_{\mathrm{DL}}(D_Y)
  + B_g \adv_{\mathrm{DL}}(D_{\mathrm{tree}}) \\
  &\qquad + N_t\bigl(2^{-4n} + 2^{-n/2}\bigr)
  + 2N_\Pi 16^{-n} + B_g \delta.
\end{aligned}
  \label{eq:total-gap}
\end{equation}
For every fixed $a$, every coefficient is polynomial in $n$, every reduction receives a single Assumption~DL challenge, and every encrypted seed bit is removed before any PRG expansion is switched. By Assumption~DL, Lemma~\ref{lem:affine}, and Section~\ref{sec:prelims},~\eqref{eq:total-gap} is negligible.

\subsection{Communication and efficiency}
\label{sec:comm}

All counts below are in bits, with the terminal link $\lambda_{L-1}$ stored in $\ell$ bits (zero-padded in high bits since $p_* \le q$).
\begin{itemize}
  \item \emph{CRS:} $4n^2\ell + 8n^2(M + 1) + Mt + \ell(nM^2 + tM^2 n + 2Mn) \le 4n^3 + 8n^5 + n^5 + n^6 + n^9 + 2n^4 < n^{50}$.
  \item \emph{Digest:} Each of the $w$ choice computations has at most $LM$ matrices of $nM\ell$ bits, totaling at most $w L M n M \ell \le n^{3 + 512 + 2 + 1 + 2 + 1} = n^{521} \le n^{530}$.
  \item \emph{Ciphertext:} One weak copy sends two layer-$0$ roots ($2M^2$ entries), two token lists per layer ($2Lrt^2 M$ entries), payload rows ($\le 2LM$ entries), shifts ($\le 2LM^2$ entries), and links ($\le 2LM^2$ entries), totaling at most
  \[
    \ell\bigl(2M^2 + 2Lrt^2 M + 2LM + 4LM^2\bigr) < n^{530}
  \]
  (the dominant token term is at most $2n^{1 + 512 + 1 + 6 + 2} = 2n^{522}$). One coded transfer costs at most $8n(n + 1) + 8n \cdot n^{530} \le n^{534}$. Including $Y$ ($|Y| \le m + n^{10}$) and at most $7n^{400}$ transfers or direct bits, the unpadded ciphertext length is at most
  \[
    m + n^{10} + 7n^{400}(1 + n^{534}) \le m + n^{950}.
  \]
  The length-$m$ term comes exclusively from $c = x \oplus \Pad_m(\omega)$ and is never repeated in digests or transfers.
  \item \emph{Running times:} All algorithms run in worst-case polynomial time with no unbounded rejection loops. For fixed $a$, $W = n^r M$ and $L = n^{512}$ are polynomial, so $\Compress$, $\Dec$, and $\Sim$ traverse the full width and all layers in time polynomial in $n$ and $|C|$. Moreover, $\Enc$ never needs to iterate over $W$: its sole operation on a width-$W$ vector is computing $J(y_0)$ in~\eqref{eq:root}. Maintaining only nonzero positions in sorted order, if the nonzero support lies inside a prefix of length $b$ together with the final entry (or final $M$ entries), one compression step maps it into a prefix of length at most $M\lceil b/t \rceil \le b/n + M$ together with the final $M$ entries (since $t \ge M$ and group boundaries align at the end). By induction with $n \ge 2$, every intermediate prefix length stays at most $|Y| + 2M$. Group indices occupy at most $1 + (r + 2)\log n$ bits, and each group takes polynomial bit operations with an absolute exponent independent of $a$ (since $r, \ell \le n$ and $t \le n^3$). Reusing $J(y_0)$ across all copies and evaluating fewer than $2m$ mask-tree expansions gives total encoder time $(m + 1)\operatorname{poly}(n)$ with an exponent independent of $a$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:main}. \hfill\qedsymbol

\section{Covered Complexity Classes and Scope}
\label{sec:scope}

For polynomial input lengths, the depth allowed by Theorem~\ref{thm:main} eventually exceeds every fixed multiple of the squared logarithm of the input length. This observation also gives shorter messages for the two previously treated classes. The original constructions for logarithmic-depth circuits and deterministic branching programs had padded digest length $n^{1400}$ and ciphertext length $n^{1500}+mn^{10}$, as recorded in the companion repository. The following coverage argument uses only Theorem~\ref{thm:main}.

\begin{corollary}[Unified coverage of $\NCtwo$, $\NCone$, and deterministic branching programs]
\label{cor:classes}
Theorem~\ref{thm:main} covers every fixed nonuniform polynomial-size fan-in-two $\NCtwo$ circuit class with polynomial input length in the fixed-class sense. In particular, it strictly subsumes the fixed-class $\NCone$ and deterministic polynomial-size branching-program results of~\cite{PW27v1} with the same rate-one communication bound $|ct| = m + n^{950}$ and shorter digest $|d| = n^{530}$.
\end{corollary}

\begin{proof}
Fix input and gate bounds $m\le n^b$ and $|C|\le n^s$ and a depth bound $c h_m^2$ with $h_m=\max\{1,\lceil\log m\rceil\}$ and positive integer constants $b,s,c$. Then $h_m\le bh$, so the depth is at most $cb^2h^2$. Thus we may fix an integer $a\ge\max\{b,s,cb^2\}$ before setup. By~\eqref{eq:working-range}, $ah^2\le n/16$, and both size bounds fit Theorem~\ref{thm:main}. For a fan-in-two $\NCone$ circuit of depth $ah$, the output cone has fewer than $2^{ah+1}\le n^{2a+1}$ occurrences even without a separate gate bound.

For branching programs, fix an integer $b\ge1$ and let a deterministic acyclic branching program have at most $n^b$ nodes on at most $n^b$ input bits. Adding absorbing reject and accept states gives $v' \le n^b + 2$ states. Every execution halts within $v'$ steps by acyclicity. The $v' \times v'$ Boolean one-step transition matrix has entries that are constants, input bits, or their complements. Boolean matrix multiplication computes multi-step reachability by induction. Padding $v'$ copies of this transition matrix with identity matrices to the next power of two and multiplying in a balanced binary tree uses fewer than $2v'$ multiplications (each at most $2(v')^3$ gates and depth $1 + \lceil \log v' \rceil$ via binary OR trees), at most $2v'$ leaf matrices (each at most $(v')^2$ gates), and a final OR over accepting states in the start row (at most $v'$ gates). The resulting circuit has at most $10(v')^4$ gates and depth at most
\[
  1 + \bigl(1 + \lceil \log v' \rceil\bigr)\lceil \log v' \rceil + \lceil \log v' \rceil
  \le \bigl(2 + (b + 1)h\bigr)^2
\]
using $v' \le n^{b+1}$. The circuit has polynomial size and depth $O(h^2)$ for fixed $b$, so the first part applies. Because this conversion is deterministic from the public program description, $\Compress$, $\Dec$, and $\Sim$ execute it identically.
\end{proof}

The enlargement in Corollary~\ref{cor:classes} is syntactic. For instance, a chain of $\lfloor n/16\rfloor$ gates is an admissible description even when a much shallower circuit computes the same function. No complexity-class separation follows. The modulus exponent still depends on the fixed class parameter $a$, and the output is one bit.

\section{Exact Limits of Scalar Checked Rounding}
\label{sec:obstruction}

In Sections~\RefRange{sec:prg}{sec:scheme} the ciphertext for a depth-$\lfloor n/16 \rfloor$ circuit has a single field of length proportional to the input length. The shifts belong to the fixed readout, and the code tolerates failed checks. Could a different scalar quantizer make the erasures negligible? We answer this question for the two identities used in Section~\ref{sec:rounding} by counting the residues on which each identity holds for every allowed error.

The counts explain our use of the $\Ftwo$ code to tolerate erasures while retaining their transcripts. A separate counting argument explains the cost of sending an independent shift for each of the $m$ input bits in a separately decodable field. Both conclusions depend on the specified observation or encoding model. They impose no general limitation on LFE.

\subsection{Optimal acceptance for arbitrary quantizers}
\label{sec:extremal}

Fix integers $p \ge 2$, $\Delta \ge 1$, $q = p\Delta$, $E \ge 0$, and $T \ge 1$, using canonical representatives $[z]_q \in \{0, \ldots, q-1\}$, and fix \emph{any} function
\[
  Q : \Zring/q\Zring \longrightarrow \{0, \ldots, p - 1\},
\]
without assuming balance, monotonicity or translation covariance. A scalar check inspects $z \in \Zring/q\Zring$ and may accept only if the required identity holds for \emph{every} integer $e$ with $|e| \le E$ and every indicated offset $l$ in the corresponding identity.
\begin{align*}
  \text{(Integer link)} && Q(z - \Delta l - e) &= Q(z) - l \quad\text{over } \Zring, && 0 \le l \le T, \tag{I}\\
  \text{(Terminal link)} && Q(z - \Delta l - e) &\equiv Q(z) - l \pmod{p}, && l \in \{-1, 0, 1\}, \tag{M}
\end{align*}
Here all arguments on the left are reduced modulo $q$. These are precisely the scalar guarantees used in Lemma~\ref{lem:rounding}. Even if the check were permitted to supply an alternative replacement value for $Q(z)$ on the right, setting $l = e = 0$ forces it to equal $Q(z)$. Write $x_+ = \max(x, 0)$.

\begin{theorem}[Exact extremal counts]
\label{thm:extremal}
Optimizing over all quantizers $Q : \Zring/q\Zring \to \{0, \ldots, p-1\}$ and all valid scalar checks, the largest possible numbers of accepted residues for~\textup{(I)} and~\textup{(M)} are respectively
\[
  N_I = (p - T)_+(\Delta - 2E)_+,\qquad
  N_M = p(\Delta - 2E)_+.
\]
The single floor quantizer $Q(z) = \lfloor [z]_q / \Delta \rfloor$ simultaneously attains both optima. Moreover, the bound $N_M$ continues to hold for any offset set containing $\{0, 1\}$.
\end{theorem}

\begin{proof}
There are two sources of loss. For the integer link, offsets exclude points along the orbits of the shift, and bounded errors exclude points near a change of the quantizer. To count them together, let $S \subseteq \Zring/q\Zring$ be any valid accepted set and form its radius-$E$ cyclic enlargement
\[
  U = \bigcup_{z \in S}\{z - E, z - E + 1, \ldots, z + E\}.
\]
For every $u = z - e$ in a contributing interval, taking $l = 0$ yields $Q(u) = Q(z)$ (both values are canonical in $\{0, \ldots, p-1\}$ even in~\textup{(M)}). Hence the identity at $z$ with error $e$ implies the zero-error identity at $u$ for every allowed $l$. In particular, $Q(u - \Delta) \ne Q(u)$ throughout $U$, since $p \ge 2$ and $1$ is an allowed offset.

For~\textup{(I)}, if $T \ge p$ then $S = \emptyset$ because $Q(z) - T < 0$. Otherwise we partition $\Zring/q\Zring$ into its $\Delta$ additive orbits under $\Delta$, each of length $p$. In each orbit choose a point $u_0$ minimizing $Q$ along the orbit. The $T$ distinct points $u_0 + j\Delta$ ($0 \le j < T$) are all excluded from $U$. Indeed, if $u_0 + j\Delta \in U$, applying the zero-error identity~\textup{(I)} at $l = j$ and $l = j + 1$ would give $Q(u_0 - \Delta) = Q(u_0) - 1$, contradicting minimality. Thus $|U| \le (p - T)\Delta$ for~\textup{(I)}, while $|U| \le p\Delta$ for~\textup{(M)}.

We now partition $U$ into maximal contiguous cyclic runs on which $Q$ is constant. We cut at every change of $Q$. If $U = \Zring/q\Zring$, a cut exists because shifting by $\Delta$ changes $Q$. Every run has length $b \le \Delta$. Otherwise its first point and the point $\Delta$ steps later would lie in the same run, contradicting $Q(u - \Delta) \ne Q(u)$ at the latter. Each $z \in S$ has its entire radius-$E$ interval contained in a single run (it lies in $U$ with constant $Q$, and cannot wrap around the full circle). Deleting $E$ endpoints on each side leaves at most $(b - 2E)_+$ accepted centers in a run of length $b$. Because $b \le \Delta$,
\[
  (b - 2E)_+ \le b \cdot \frac{(\Delta - 2E)_+}{\Delta}
\]
(when $b > 2E$ this follows from $2E/b \ge 2E/\Delta$, and otherwise the left-hand side is $0$). Summing over all runs and applying the bounds on $|U|$ proves $|S| \le N_I$ and $|S| \le N_M$.

For attainment we use $Q(z) = \lfloor [z]_q/\Delta \rfloor$. Writing $[z]_q = j\Delta + f$, we see that accepting $E \le f < \Delta - E$ (and also $j \ge T$ for~\textup{(I)}) keeps $f - e \in [0, \Delta - 1]$, proving both identities and matching the counts even when either factor is zero.
\end{proof}

\subsection{Joint tests, exact scale tradeoff, and two restricted barriers}
\label{sec:barriers}

The individual counts also control a test that can inspect an entire block. The restriction that matters is what acceptance certifies at each coordinate.

\begin{corollary}[Joint checks]
\label{cor:joint}
For $J$ integer links and $K$ terminal links with independent uniform observations in $\Zring/q\Zring$, the maximum probability of accepting a whole block while certifying~\textup{(I)} and~\textup{(M)} coordinatewise is
\begin{equation}
  \left(\frac{(p - T)_+(\Delta - 2E)_+}{q}\right)^J
  \left(\frac{p(\Delta - 2E)_+}{q}\right)^K
  \label{eq:joint-opt}
\end{equation}
(with an empty product equal to $1$), even if distinct quantizers are fixed per coordinate and the check inspects the entire block with randomness (or uses public randomness independent of the observations).
\end{corollary}

\begin{proof}
Any tuple accepted with positive probability must lie in the Cartesian product of the coordinatewise safe sets, because failing any single coordinate violates the required guarantee. Independence, uniformity, and Theorem~\ref{thm:extremal} yield the upper bound~\eqref{eq:joint-opt}, attained by the coordinatewise floor checks. Averaging handles independent public randomness.
\end{proof}

Setting $p = p_*$, $J = 2M^2(L - 1)$, and $K = 1$ recovers equation~\eqref{eq:pass-prob} exactly. Links certifying only equality after a many-to-one linear map, exploiting extra error structure, or restricting attainable offsets could have different optima.

Increasing the scale leaves more safe remainders but fewer quotient values. The scale that balances the two losses need not divide the modulus.

\begin{corollary}[Optimal choice of scales]
\label{cor:scales}
Suppose $E, T > 0$, $J \ge 1$, $K = 0$, and $q$ is fixed. Positive acceptance requires a divisor $\Delta \mid q$ in $(2E, q/T)$, for which the optimal single-coordinate acceptance probability is
\[
  F(\Delta) = 1 + \frac{2ET}{q} - \frac{2E}{\Delta} - \frac{T\Delta}{q}.
\]
This is maximized at the admissible divisor closest to $\Delta_0 = \sqrt{2Eq/T}$ in absolute logarithmic distance (ties allowed). Whenever $q > 2ET$, the block acceptance probability obeys the continuous upper bound
\[
  \bigl(1 - \sqrt{2ET/q}\bigr)^{2J},
\]
with equality in the positive case if and only if $\Delta_0$ is an admissible divisor, $\Delta = \Delta_0$ is chosen, and optimal checks are used.
\end{corollary}

\begin{proof}
Expanding~\eqref{eq:joint-opt} gives $F(\Delta)$. With $x=\Delta/\Delta_0$ the two subtracted terms sum to $\sqrt{2ET/q}\,g(x)$, where $g(x) = x + 1/x$. Since $g(x)=g(1/x)$ and $g(x)-g(y)=(x-y)(1-1/(xy))>0$ for $x>y\ge1$, the optimum occurs at the smallest $|\log x|$. Only $x=1$ gives $g(x)=2$, yielding the stated bound and equality criterion.
\end{proof}

Uniformity of the inspected residue turns an acceptance count into an erasure bound. Independently, the shift format constrains communication.

\begin{corollary}[Two restricted barriers]
\label{cor:barriers}
The following limits concern the observation law and the encoding format, respectively.
\begin{enumerate}
  \item For $E \ge 1$, every mandatory scalar check of type~\textup{(I)} or~\textup{(M)} evaluated on a residue $z$ that is uniform in $\Zring/q\Zring$ conditional on the fixed quantizer and any independent public coins has erasure probability at least $\min(1, 2E/\Delta) \ge \min(1, 2E/q)$. For any polynomial modulus $q$, this erasure probability cannot be negligible; consequently, any proof charging the occurrence of \emph{any} scalar erasure as its full statistical simulation loss cannot achieve negligibility from that bound alone.
  \item Suppose a protocol transmits $J$ independent uniform shifts in $\Zring/q\Zring$ inside a separately losslessly decodable fixed-length field, with any decoding side information independent of the shifts. Then that field requires at least $\lceil J \log_2 q \rceil$ bits (attained by digit concatenation when $q$ is a power of two). Whenever $J \ge m$ and $q \to \infty$, such a format cannot achieve a rate-one bound $m(1 + o(1)) + P(n)$ uniform over fixed class exponents with one fixed polynomial $P$.
\end{enumerate}
\end{corollary}

\begin{proof}
For Part~1, conditional uniformity turns the accepted count into a probability by division by $q$. Thus $N_I,N_M\le p(\Delta-2E)_+$ and $\Delta\le q$ give the claimed lower bound. If $q\le n^b$ eventually, the bound is at least $n^{-b}$. For Part~2, fix any independent side information; all $q^J$ tuples must map to disjoint decodable encodings, forcing at least $\lceil J \log_2 q \rceil$ bits. Taking $m = n^a$ with $a > \deg P$ makes $P(n)/m \to 0$ while the length divided by $m$ is at least $\log_2 q \to \infty$.
\end{proof}

In Section~\ref{sec:rounding}, an erasing copy exposes one row of the sharing in the simulation. The probability that too many rows are exposed or that the mask on those rows has insufficient rank is exponentially small. Because the generator of Section~\ref{sec:prg} expands a single seed, the number of lattice shifts depends only on the fixed decryption program $\Pi$ and the transfer parameters. Thus $c = x \oplus \Pad_m(\omega)$ is the only field of length $m$.

\subsection{Deterministic finite verification}
\label{sec:verification}

The finite examples in \texttt{verify.py} use exact integer arithmetic and the Python standard library. The 17 deterministic groups make no explicit data-file or network calls. Their scope includes the following checks.
\begin{itemize}
  \item For $a=1,9,317,1001$ the program tests selected sufficient inequalities for the working range, error recurrences, sample counts, communication and hybrid budgets. The explicit $q/\sigma$ bounds are proved analytically in Section~\ref{sec:conventions}.
  \item Small affine families test the moments and joint distance estimate of Lemma~\ref{lem:affine}. The arithmetic tests compare final expansion words in~\eqref{eq:prg} with direct arithmetic, exercise small primitives and check size formulas. They do not compare independent internal gate traces. Other tests enumerate shallow pad trees, readout carries, gate tables and small branching programs.
  \item A zero-error masked evaluation and small matrix tests complement a noisy fixture with six live wires over 24 levels. Each refresh uses a column-specific 16-slot program and deterministic errors in $\{-1,0,1\}$. The fixture checks each wire's decoded bit and upper bounds before and after refresh. It compares the two maxima over all 432 pairs. A reset to a common bound allows individual errors to increase.
  \item Further groups test public translations, sparse compression, expansion and transition identities, two-link transcripts including erasures, binary rank and exposure counts, permutation products, and the scalar extrema and scale rules on finite grids.
\end{itemize}
The proofs of asymptotic correctness and security are analytic. The program neither implements the full simulation nor tests Assumption~DL.

\subsection{Lean~4 formalization}
\label{sec:lean4}

A companion Lean~4 archive (\texttt{RateOneAdaptiveNC2LFE.tar.gz}) accompanies version~1.1.1 as a separate release asset. Its root theorem \texttt{RateOneAdaptiveNC2LFE.main\_theorem} formalizes finite-model statements of all twenty-two numbered results in this paper together with non-vacuity specializations in \texttt{RateOneAdaptiveNC2LFE.Examples.nonvacuity}, checked under standard Lean~4 axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and an independent external kernel verifier. Plain decision-LWE hardness, uniform polynomial-time realization of the reductions, the passage from finite distinguishing losses to computational negligibility, and bit-level serialization of the CRS, digest, and ciphertext fields into typed operations remain outside the formalization; full theorem-by-theorem mappings and scope boundaries are documented in \texttt{SCOPE.md} inside the archive.

\section*{Author Contributions and Use of AI}
\addcontentsline{toc}{section}{Author Contributions and Use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean 4 formalization, verification scripting, and manuscript preparation.

{\raggedright
\pdfbookmark[1]{References}{references}
\addtocontents{toc}{\protect\contentsline{section}{References}{\thepage}{references.1}}

}

\end{document}